\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Frey--Mazur for a moving family of CM elliptic curves}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Frey--Mazur for a Moving Family of CM Elliptic Curves},
  pdfkeywords={Frey--Mazur conjecture, complex multiplication, cuspidal torsion, Eisenstein ideals, Rankin--Selberg nonvanishing, modular curves}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Nm}{\operatorname{N}}
\newcommand{\Gal}{\operatorname{Gal}}

\allowdisplaybreaks[2]
\begin{document}
\title{Frey--Mazur for a Moving Family of CM Elliptic Curves}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let $p\ge19$ be prime with $p\equiv2,5\pmod9$, and put $\alpha=2,1$, respectively. For $b\in p^\alpha(\Q^\times)^3$, let $E_b:y^2=x^3+b$. We prove that the elliptic curves over $\Q$ with $p^n$-torsion Galois module isomorphic to $E_b[p^n]$ ($n\ge1$) are precisely $E_b$ and $E_{-27b}$ up to rational isomorphism. A weighted Hasse derivative identity for CM two-isogenies produces, at every such level, a newform satisfying an Eisenstein congruence, with nonzero central Rankin--Selberg value and nontrivial cuspidal image in its optimal quotient. Rank stability over a cubic orbit field then excludes all denominator primes without conductor or height bounds. A relative mod-$p^2$ trace comparison and a valence argument complete the classification and determine the rational points on both Weil-pairing twists.
\end{abstract}


\section{Introduction and main results}\label{sec:introduction}
The optimistic form of the Frey--Mazur conjecture (cf. \cite[Introduction]{StudniaVtwo}) predicts that isomorphic $p$-torsion Galois modules of rational elliptic curves imply rational isogeny for primes $p>17$. We prove an exact isomorphism classification for a family in which the reference curve varies with $p$.

Write $G_\Q=\operatorname{Gal}(\overline\Q/\Q)$, and let $E[p^n]$ denote the full $G_\Q$-module of geometric $p^n$-torsion points of an elliptic curve $E/\Q$. Write $E\sim_\Q F$ and $E\simeq_\Q F$ for rational isogeny and isomorphism, and $N_E$ for the conductor. Call $p$ \emph{admissible} if it is prime, $p\ge19$, and $p\equiv2,5\pmod9$. Set
\[
 \alpha(p)=\begin{cases}2,&p\equiv2\pmod9,\\1,&p\equiv5\pmod9,\end{cases}
 \qquad E_b:y^2=x^3+b,\qquad b\in p^{\alpha(p)}(\Q^\times)^3.
\]
Thus $E_b$ ranges over the quadratic twists of $y^2=x^3+p^{\alpha(p)}$, up to rational isomorphism.
\begin{theorem}[Moving CM classification]\label{thm:cm-main}
Let $p$ be admissible and let $E_b$ be as above. For every elliptic curve $F/\Q$ and every integer $n\ge1$,
\[
 F[p^n]\simeq E_b[p^n]\quad\Longleftrightarrow\quad
 F\simeq_\Q E_b\ \text{or}\ F\simeq_\Q E_{-27b}.
\]
In particular, if the congruence holds, then $j(F)=0$ and there is a rational isogeny of degree prime to $p$ between $E_b$ and $F$.
\end{theorem}
The two classes are distinct and joined by a rational three-isogeny, as also follows from the known CM isogeny-graph classification \cite[Section~3, Table~5]{ChiloyanLozano}. Consequently the assertion at every depth $n\ge1$ follows from the forward implication at depth one: restriction gives the residual congruence, and the degree-three isogeny induces an isomorphism on $p^n$-torsion for every $n$. Theorem~\ref{thm:cm-pairings} determines the rational points on the two square classes of Weil-pairing twists of $X(p^n)$.

\subsection*{The integrality problem}
Unlike bounded-conductor computations \cite{CF}, our classification does not impose an a priori bound on the conductor or height of the comparison curve. It is a number-field result, distinct from the geometric function-field theorem of Bakker and Tsimerman \cite{BT}.

Studnia \cite{StudniaVtwo} develops the theory of rank-zero quotients of twisted full-level Jacobians using central Rankin--Selberg values against cubic Artin representations. His Theorem~A settles the level-$23$ reference curve. For the moving family above, his Theorem~E and Proposition~4.3.3 restrict denominator primes to exceptional primes for a cyclotomic ideal, prove integrality for admissible $p\le10000$ by a finite calculation, and yield rational isogeny for $p\in\{23,29,41,47,59\}$ (Corollary~4.3.4). The present article replaces that finite integrality verification by a uniform argument, without an upper bound on $p$ or on the denominator primes and without a conjecture on exceptional primes. A separate trace-comparison argument then extends the isogeny conclusion to the entire family.

This is a global classification for a prescribed Galois module, rather than a statement about containment of the Galois image in a Cartan normalizer. The classification of CM models with specified $\ell$-adic representations in \cite{GJLY} concerns curves already assumed to have CM. Here the comparison curve is arbitrary. For a related use of rank-zero targets to determine modular-curve rational points at bounded levels, see \cite{MayleRouse}. Our input from Studnia is his local residual-image description, the rank-zero theorem (using Kings--Loeffler--Zerbes \cite{KLZ}), and the eigenline toric-period formula (using the explicit Waldspurger formula of Cai--Shu--Tian \cite{CST}). We use these results together with the optimal-subquotient theorem of Emerton \cite{EmertonOptimal}, the Legendre Hecke relation of Lecouturier \cite{LecouturierHigher}, and the power theorem of Auer and Top \cite{AuerTop}.

\subsection*{An Eisenstein-local nonvanishing mechanism}
Let $c_p=[0]-[\infty]\in J_0(p)(\Q)$ be the classical cuspidal class, of order $M_p=\operatorname{num}((p-1)/12)$ by Mazur \cite{MazurEisenstein}. For the cubic Artin representation attached to the moving family, write $g$ for its weight-one theta series (of level $108$). Let $\pi:J_0(p)\twoheadrightarrow A_p$ be the optimal quotient attached to the rational newform orbits with $L(f,g,1)\ne0$ for some conjugate of $f$. An orbit sum of cyclic $p$-isogenies has a particularly simple cuspidal specialization at a denominator prime. The three such sums in the cubic setting have incompatible specializations if $\pi(c_p)\ne0$. Rank stability over the cubic orbit field, deduced from Studnia's rank-zero quotient, forces them to be torsion. This proves integrality once a nonzero image of $c_p$ is established (Corollary~\ref{cor:cm-integrality}). Crucially, the torsion comparison takes place in the actual optimal quotient; the isogeny used to prove rank stability is not used to transport torsion.

The arithmetic step is a single Frobenius-invariant CM divisor. Let $J=-12288000$ be the singular modulus of the order of discriminant $-27$. Its three degree-two quotients have CM by the order of discriminant $-108$. After reduction at an admissible $p$, label their invariants $j_1,j_2,j_3$ so that Frobenius exchanges the first two labels and fixes the third (with multiplicities retained). For a supersingular invariant $j$, write $P_p(j)$ for the product of the Hasse polynomial derivatives at the distinct Legendre parameters above $j$, and put $\mathcal P_p(j)=P_p(j)^{w_j}$, where $w_j=|\operatorname{Aut}(E_j)|/2$. We establish the exact identity
\[
 \frac{\mathcal P_p(j_1)\mathcal P_p(j_2)}{\mathcal P_p(j_3)^2}=t_p^{-3},\qquad
 t_p^3-48003t_p^2+3t_p-1=0,
\]
where $t_p=x(1-x)\in\F_p^\times\setminus\{1\}$ and $x^p=1-x$ (at the special parent for $p=23$, take $x=1/2$). This identity also applies at collisions and special supersingular vertices. The Auer--Top power theorem implies $o_p=\ord(t_p)\mid M_p$. In particular $o_p>1$.

Theorem~\ref{thm:cm-single-factor} uses this identity to extract, for every prime $r\mid o_p$, a single rational newform orbit of level $p$ and a prime $\mathfrak r\mid r$ of its coefficient field satisfying
\[
 a_p(f)=1,\qquad L(f^\sigma,g,1)\ne0\quad\text{for all conjugates }f^\sigma,
\]
\[
 a_q(f)\equiv q+1\pmod{\mathfrak r}\quad(q\ne p\text{ prime}),
 \qquad r\mid\ord(\pi_f(c_p)).
\]
Here $\pi_f$ is the optimal quotient of that orbit. Nonvanishing is in characteristic zero; the Eisenstein congruence concerns Hecke eigenvalues, not normalized $L$-values. Theorem~\ref{thm:cm-survival} gives the quantitative divisibility $o_p\mid\ord(\pi(c_p))$. The arithmetic argument works for six class-number-three orders with a class-number-one parent, and Theorem~\ref{thm:cm-six} applies it without a prescribed CM reference curve.

\subsection*{From integrality to isomorphism}
A common quadratic twist puts both curves in the setting of conductor $108p^2$ once integrality is known. Theorem~\ref{thm:cm-integral-budget} eliminates the anticyclotomic component of the relative mod-$p^2$ deformation using a count of primitive pairs in a hexagon. It gains one trace digit at split primes; symmetrizing by the quadratic character of $\Q(\sqrt{-3})$ then allows a characteristic-zero valence argument at the original level. At $p=23$ two cusps related by the Atkin--Lehner involution supply the needed bound. The known rational CM isogeny class is recalled, with an elementary proof, in Theorem~\ref{thm:cm-isoclass}. No appeal to a finite exceptional-prime computation or to the level-$23$ classification is needed in this proof.

\paragraph{Relation to the preceding methods.} The two-isogeny derivative comparison is related to \cite[Theorem~3.11]{LecouturierHigher}; the power theorem and the rank-zero and toric-period results are also existing inputs. Our arithmetic contribution is the weighted Frobenius-invariant contrast, valid at special vertices and collisions, and its application to cuspidal survival and Eisenstein-local nonvanishing (Theorems~\ref{thm:cm-survival}--\ref{thm:cm-single-factor}). The second main contribution is the relative mod-$p^2$ trace argument (Theorem~\ref{thm:cm-integral-budget}). The classification at higher depth and the paired rational-point counts are consequences of the depth-one classification, not separate higher-level nonvanishing results.

\subsection*{Organization and scope}
Sections~\ref{sec:cm-orbits}--\ref{sec:cm-cubic} establish the geometric rank obstruction; Sections~\ref{sec:cm-eisenstein}--\ref{sec:cm-CMsurvival} establish the Eisenstein and CM arithmetic. Section~\ref{sec:cm-isogeny} completes the classification, and Sections~\ref{sec:cm-pairings} and \ref{sec:cm-integral} give applications. Appendix~\ref{app:cm-certificates} supplies exact arithmetic checks and finite Brandt-matrix computations, including a comparison with the actual cuspidal orders of the optimal quotients at five representative levels. These computations are not a finite-range substitute for the uniform argument. We assume no GRH, $abc$, or height-conductor conjecture. The results concern this family, not the general Frey--Mazur conjecture. The main logical dependence is as follows: Proposition~\ref{prop:cm-stability} and Corollary~\ref{cor:cm-integrality} reduce integrality to cuspidal survival; Lemmas~\ref{lem:cm-full-uniqueness}--\ref{lem:cm-raw-equivariance} and \ref{lem:cm-toric-support}--\ref{lem:cm-norm-contrast} establish that survival in Theorems~\ref{thm:cm-survival} and \ref{thm:cm-single-factor}. Corollary~\ref{cor:cm-moving-integral} and Theorems~\ref{thm:cm-integral-budget} and \ref{thm:cm-isoclass} then prove Theorem~\ref{thm:cm-main}. Numbered citations to Studnia and Lecouturier refer to the arXiv versions specified in the bibliography.

\paragraph{Conventions.} Unless stated otherwise, elliptic curves and isogenies are over $\Q$, and complex multiplication refers to geometric endomorphisms. For a finite cyclic multiplicative group, a full $r$-primary logarithm means a surjective homomorphism to its entire additive $r$-primary cyclic quotient. We use arithmetic Frobenius, of determinant $q$ at a rational prime $q$.

\section{Orbit points and cusp specialization}\label{sec:cm-orbits}
We first develop the geometric obstruction without assuming the existence of a CM reference curve. The target is an actual quotient of the prime-level Jacobian, not an isogenous replacement. This distinction is important for torsion.
Let $p\ge5$ be prime, $F/\Q$ an elliptic curve, and $\mathcal L=\mathbb P(F[p])$ the set of its $p+1$ cyclic subgroups of order $p$ over $\overline\Q$. Let $\Omega=\{O_1,\ldots,O_r\}$ be a Galois-stable partition of $\mathcal L$ with $r\ge2$, and assume that Galois acts transitively on the blocks. Each block then has size $s=(p+1)/r$. Transitivity on individual lines is sufficient but not necessary. Let $L/\Q$ be the splitting field of the action on $\Omega$ (the fixed field of its kernel), $G=\Gal(L/\Q)$, and $M_i=L^{G_i}$ for the stabilizer $G_i$ of $O_i$. Write $\pi:J_0(p)\twoheadrightarrow A$ for a rational abelian variety quotient and put
\[
 c_A=\pi([0]-[\infty]),\qquad m_A=\ord(c_A).
\]
For each line $D\in\mathcal L$ let $P_D=(F,D)\in X_0(p)(\overline\Q)$ be the point of the cyclic subgroup moduli problem, and define
\[
 a_i=\sum_{D\in O_i}\pi([P_D]-[\infty])\in A(M_i).
\]
The orbit sum is defined over the field fixed by its block stabilizer, whether or not the individual cyclic subgroups are defined there. No choice of a Weil pairing or full-level marking is necessary. When $j(F)$ is nonintegral, it is different from $0,1728$, so the forgetful map is unramified over $j(F)$ and distinct cyclic subgroups give distinct geometric points. The function $j-j(F)$ on $X_0(p)$ has zero divisor $\sum_{D\in\mathcal L}[P_D]$ and pole divisor $[\infty]+p[0]$ (the cusp widths are $1$ and $p$). Applying $\pi$ to the resulting principal-divisor relation gives (in this nonintegral setting)
\begin{equation}\label{eq:cm-trace}
 \sum_i a_i=pc_A.
\end{equation}
For a finite Galois set $\Omega$, let $\Q[\Omega]_0$ denote the augmentation subrepresentation of the permutation representation $\Q[\Omega]$.
\begin{lemma}[Cuspidal specialization of orbit sums]\label{lem:cm-orbit-specialization}
Suppose $v_\ell(j(F))<0$ at a rational prime $\ell\ne p$. At a fixed place of $L$ above $\ell$, let $O_k$ contain the distinguished toric line in the Tate curve uniformization. Then $A$ has good reduction at $\ell$ and $a_i$ reduces to $(s-\boldsymbol 1_{i=k})c_A$.
\end{lemma}
\begin{proof}
Since $\ell\ne p$, both $X_0(p)$ and $J_0(p)$ have good reduction at $\ell$ \cite{DR73}; the quotient $A$ has good reduction as well, by the N\'eron--Ogg--Shafarevich criterion. Fix an embedding of $L$ into $\overline\Q_\ell$. The Tate uniformization \cite[Chapter V]{Silverman2} over a sufficiently large finite local extension identifies the $p+1$ cyclic subgroups with the toric subgroup $\mu_p$ and the $p$ other lines. To verify the cusp labels, use both degeneracy maps, with invariants $j=j(E)$ and $j'=j(E/D)$. In the compactification by generalized elliptic curves \cite{DR73}, the two disjoint cusp sections away from $p$ have Tate charts of widths $1$ and $p$. At $\infty$ the chart is $(\operatorname{Tate}(u),\mu_p)$, with leading terms $j=u^{-1}+O(1)$ and $j'=u^{-p}+O(1)$. The Atkin--Lehner involution interchanges the degeneracy maps and the cusps, giving the reversed expansions at $0$. These charts have integral $j$-expansions and unit leading coefficients away from $p$. Thus at a point reducing to a cusp the ratio $v_\ell(j')/v_\ell(j)$ is $p$ at $\infty$ and $1/p$ at $0$. A point with $v_\ell(j)<0$ must specialize to a cusp. The toric quotient of a Tate curve of parameter $q$ has parameter $q^p$; the other quotients have parameters $\zeta_p^u q^{1/p}$ with $0\le u<p$. Their valuation ratios identify exactly the toric line with the width-one cusp $\infty$ and the other $p$ lines with $0$. The calculation may be made in a common finite extension containing the individual points, a splitting field for the Tate curve, and the indicated roots of $q$. No individual line need be defined over $L_\lambda$: compatibility of reduction with extension of residue fields and injectivity on residue-field points descend the equality for each orbit sum. It is unchanged by a quadratic twist. Since the rational cusp classes and the morphism $X_0(p)\to A$, $P\mapsto\pi([P]-[\infty])$, extend at $\ell$, the reduction of $a_i$ is that of $(s-\boldsymbol 1_{i=k})c_A$, where $O_k$ contains the distinguished toric line. Thus, in the good-reduction model over $L_\lambda$,
\begin{equation}\label{eq:cm-reduction}
 a_i\equiv(s-\boldsymbol 1_{i=k})c_A\pmod{\text{kernel of reduction}}.
\end{equation}
\end{proof}

\section{The cubic Artin quotient and rank stability}\label{sec:cm-cubic}
Throughout this section assume $p\ge11$. Let $F/\Q$ have full residual image $N(C)$, with inertia at $p$ properly contained in $C$. The local hypotheses in \cite[Section 2.1]{StudniaVtwo} then give index-three inertia, $p\equiv2,5\pmod9$, and an imaginary quadratic Cartan field $K$ inert at $p$. The cube subgroup has index three in $C$ and contains the scalars, since $3\nmid p-1$. The normalizer acts on the resulting three blocks through $N(C)/C^3\simeq S_3$. The cubic field $M$ is fixed by a stabilizer of one block. Its permutation representation is $\boldsymbol 1\oplus W$, with $W$ the standard two-dimensional representation. Equivalently $W=\operatorname{Ind}_{G_K}^{G_\Q}\psi$, where $\psi$ is either nontrivial cubic character of the Cartan quotient pulled back to $G_K$. Passage to the contragredient replaces the character on $C$ by its inverse (up to the field involution), and does not change $W$ up to isomorphism. Let $g$ be the weight-one theta series attached to $W$. This is the cubic Artin representation in Studnia's Situation~2.4.5.

We use the Rankin--Selberg $L$-function convention of \cite[Section 2.6]{StudniaVtwo}, with central point $s=1$. Let $\mathcal F$ be the set of weight-two level-$p$ normalized newforms obtained by taking all Galois orbits containing a form $f$ with $L(f,g,1)\ne0$. Let $J_0=J_0(p)$, and let $Z_0$ be the connected abelian subvariety formed by the complementary rational newform factors. Define the optimal quotient $\pi:J_0\twoheadrightarrow A_p=J_0/Z_0$. In particular, $Z_0$ is the actual connected kernel, not a chosen subgroup up to isogeny. If $\mathcal F$ is empty, $A_p=0$. Put $c_p=[0]-[\infty]$ and $c_{A_p}=\pi(c_p)$.

For a rational abelian variety $A$, let
\[
 T_A=\ker(\operatorname{Tr}_{M/\Q}:\operatorname{Res}_{M/\Q}(A_M)\longrightarrow A).
\]
This kernel is connected (over $\overline\Q$ it is the kernel of the sum of three coordinates). The trace image on rational points contains $[3]A(\Q)$, so
\begin{equation}\label{eq:cm-rank}
 \operatorname{rank}T_A(\Q)=\operatorname{rank}A(M)-\operatorname{rank}A(\Q).
\end{equation}
\begin{proposition}[Rank stability over the cubic field]\label{prop:cm-stability}
Let $\mathcal S_0\subseteq\mathcal F$ be any nonempty union of rational newform orbits, and let $A$ be the corresponding optimal quotient of $J_0(p)$. Then
\[
 T_A\text{ is a rational isogeny factor of } B_{\mathcal S_0,3},\qquad
 \operatorname{rank}A(M)=\operatorname{rank}A(\Q).
\]
Here $B_{\mathcal S_0,3}$ is the rank-zero quotient from \cite[Situation 2.4.5 and Corollary 2.6.4]{StudniaVtwo}. This conclusion is about isogeny and Mordell--Weil rank only, not an identification of the integral torsion subgroups of the two abelian varieties.
\end{proposition}
\begin{proof}
Fix an auxiliary rational prime $\lambda\ne p$ and put $k=\Q_\lambda$. Choose a number field containing the Fourier coefficients and character values in Studnia's decomposition, fix a place above $\lambda$, and enlarge its completion to a finite extension $k'/k$ splitting the indicated Hecke decompositions. The rational Tate modules are over $k$; only the decompositions below use $k'$. The projection formula for induction gives a $G_\Q$-equivariant identification
\[
 V_\lambda(\operatorname{Res}_{M/\Q} A_M)
 \simeq \operatorname{Ind}_{G_M}^{G_\Q}\bigl(V_\lambda(A)|_{G_M}\bigr)
 \simeq V_\lambda(A)\otimes_{\Q_\lambda}\operatorname{Ind}_{G_M}^{G_\Q}\boldsymbol 1.
\]
Under this identification the trace map is induced by augmentation on the permutation representation of the three embeddings of $M$. The trace kernel is connected, so the corresponding rational Tate sequence is exact. Thus
\[
 V_\lambda(T_A)\simeq V_\lambda(A)\otimes_{\Q_\lambda}
      \ker(\Q_\lambda^3\xrightarrow{\sum}\Q_\lambda).
\]
The last two-dimensional representation is the standard representation of $S_3$; on the cubic rotations its two characters are the nontrivial cubic character and its inverse. It is the Artin representation attached to $g$. The ordinary and contragredient conventions give the same standard representation: identifying the dual Cartan space using the nondegenerate trace form on $\F_{p^2}$ sends the dual of multiplication by $a$ to multiplication by $a^{-1}$, and the involution $z\mapsto z^p$ remains an involution. The cubic rotations are therefore inverted and the reflections remain reflections, which does not change the induced two-dimensional representation. In particular this is an identification of the characteristic-zero Artin representations of the block action and of the twisted modular Jacobian, not an identification of residual representations in characteristic $p$. For each distinct normalized newform $f\in\mathcal S_0$ (including each conjugate, not just one representative per orbit), let $V_{f,\lambda}$ be its two-dimensional representation over $k'$. The prime-level newform decomposition gives
\[
 V_\lambda(A)\otimes_k k'\simeq\bigoplus_{f\in\mathcal S_0}V_{f,\lambda},\qquad
 V_\lambda(T_A)\otimes_k k'\simeq\bigoplus_{f\in\mathcal S_0}(V_{f,\lambda}\otimes_{k'}W_{k'}).
\]
Each summand of the first sum occurs once: the weight-two level-$p$ cusp space has no oldforms from level one. In \cite[Corollary 2.2.5]{StudniaVtwo}, the first family of summands, indexed by the prime-level newforms of trivial character and the permitted normalizer representations, contains a copy of $V_{f,\lambda}\otimes((\operatorname{Ind}_{C}^{N(C)}\psi)\circ\rho^*)$ for each such $f$. The two nontrivial cubic characters have the same induced representation, identified above with $W_{k'}$ after composition with the residual action. Proposition 2.4.3 and Situation 2.4.5 retain these summands in $B_{\mathcal S_0,3}$, since the saturation contains all the specified pairs. Corollary 2.6.4 applies because $\mathcal S_0$ is Galois stable and each orbit contains a nonvanishing central value. Only the occurrence of the displayed direct sum is required, not the absence of additional summands.

Here is an explicit rational descent that does not require absolute irreducibility of the tensor factors. Put $U=V_\lambda(T_A)$ and $V=V_\lambda(B_{\mathcal S_0,3})$. The decomposition supplies an injective equivariant map $U\otimes_k k'\to V\otimes_k k'$. The base change map
\[
 \operatorname{Hom}_{G_\Q}(U,V)\otimes_k k'\longrightarrow
 \operatorname{Hom}_{G_\Q}(U\otimes_k k',V\otimes_k k')
\]
is an isomorphism, since equivariance is a system of linear equations on a finite-dimensional space, with a finite subsystem defining the same solution space. The locus of injective maps is nonempty and Zariski open (some maximal minor is nonzero); since $k$ is infinite it has a $k$-point. Faltings's Hom theorem \cite{Faltings} identifies this Hom space with $\operatorname{Hom}_{\Q}(T_A,B_{\mathcal S_0,3})\otimes_\Z k$. The rational Hom space is dense in its $\lambda$-adic scalar extension, and injectivity is also $\lambda$-adically open. A rational homomorphism up to isogeny with injective Tate map therefore exists. Clearing denominators gives a homomorphism over $\Q$ with finite kernel; Poincar\'e reducibility makes its image, isogenous to $T_A$, a rational isogeny factor. Corollary 2.6.4 of Studnia gives finite $B_{\mathcal S_0,3}(\Q)$. The rank of each rational isogeny factor of a rank-zero abelian variety is zero, so $T_A(\Q)$ is finite and \eqref{eq:cm-rank} gives the claimed equality.
\end{proof}

\begin{corollary}[Integrality from a surviving cuspidal class]\label{cor:cm-integrality}
In the cubic setting above, let $A$ be the optimal quotient for any union of rational newform orbits contained in $\mathcal F$. If $c_A=\pi_A(c_p)\ne0$, then $j(F)\in\Z$. In particular, a nonintegral residual realization forces the actual image of $c_p$ in $A_p$ to vanish.
\end{corollary}
\begin{proof}
A nonzero cuspidal image implies $A\ne0$, so the selected subset is nonempty. Proposition~\ref{prop:cm-stability} gives rank stability over the cubic orbit field $M$ and over each of its conjugates. We use only the trace and reduction identities \eqref{eq:cm-trace} and \eqref{eq:cm-reduction}.

Suppose that $j(F)$ is nonintegral, and choose a denominator prime $\ell$. By \cite[Propositions 2.1.2--2.1.3]{StudniaVtwo}, $\ell\ne p$ and $\ell\equiv\pm1\pmod p$, hence $\ell>p$. Use the three Cartan blocks of size $s=(p+1)/3$, their splitting field $L$, and their orbit sums $a_1,a_2,a_3$ in $A(L)$, as in Section~\ref{sec:cm-orbits}. Rank stability implies that $A(M_i)\otimes\Q=A(\Q)\otimes\Q$ inside $A(L)\otimes\Q$ for each of the three orbit fields $M_i$. Consequently the three conjugate orbit sums have the same rational Mordell--Weil class. Their sum is $pc_{A}$ by \eqref{eq:cm-trace}; thus their common class is zero and all three sums are torsion.

Let $a_i^{(\ell')}$ denote the prime-to-$\ell$ component of this torsion point. This component is defined canonically by primary decomposition and commutes with Galois action. Fix one place of $L$ above $\ell$ and number the blocks so that the toric subgroup belongs to the first. Formula \eqref{eq:cm-reduction}, followed by projection onto the prime-to-$\ell$ torsion of the finite residue-field group, gives
\[
 \overline{a_1^{(\ell')}}=(s-1)\overline{c_{A}},\qquad
 \overline{a_2^{(\ell')}}=\overline{a_3^{(\ell')}}=s\overline{c_{A}}.
\]
Here $c_{A}$ has order prime to $\ell$ by Mazur's formula \cite{MazurEisenstein} and $\ell>p$. Good reduction at $\ell$ is injective on prime-to-$\ell$ torsion, so the displayed equalities hold before reduction. In particular all three $a_i^{(\ell')}$ are rational points. As they are conjugate under the transitive block action, they must be equal. Subtracting the first equality from the second gives $c_{A}=0$, a contradiction.

This proves integrality without a torsion comparison across an isogeny or a formal immersion.
\end{proof}

\section{Eisenstein-local detection of cuspidal torsion}\label{sec:cm-eisenstein}
Write $\mathcal S$ for the set of supersingular $j$-invariants in characteristic $p$, $X=\Z[\mathcal S]$ for the supersingular module and $X^0=\ker(\deg:X\to\Z)$. The integral cuspidal Hecke algebra $\mathbb T$ acts on $X^0$ and $J_0(p)$, with $T_p$ the Frobenius permutation on $X$ (on the cuspidal module this corresponds to $-w_p$, where $w_p$ denotes the Atkin--Lehner involution). Let $V_{\mathcal F}$ be the rational sum of the selected Hecke eigenspaces in $X^0\otimes\Q$. Mazur's cuspidal order formula \cite{MazurEisenstein} gives $M_p=\operatorname{ord}(c_p)=\operatorname{num}((p-1)/12)$. For a prime $r\mid M_p$ and $b=v_r(M_p)$, the Eisenstein character $\chi_r:\mathbb T\to R=\Z/r^b\Z$ describes the Hecke action on the $r$-primary component of $c_p$; it sends $T_q$ to $q+1$ for $q\ne p$ and $T_p$ to $1$. We use the weighted pairing on $X$ given by
\[
 \langle[j],[j']\rangle=w_j\delta_{j,j'},\qquad w_j=|\operatorname{Aut}(E_j)|/2.
\]
The classical cuspidal subgroup is not replaced by its image under any unspecified isogeny.
\begin{lemma}[Primary detection by the selected annihilator]\label{lem:cm-direct-primary}
Let $A=J_0(p)/Z$ be the optimal quotient for any union of rational newform orbits, let $V_A$ be its spectrum in $X^0\otimes\Q$, and put $\mathfrak a=\operatorname{Ann}_{\mathbb T}(A)$. For any $r^b\Vert M_p$ and any Eisenstein-linear functional $L:X^0\to R=\Z/r^b\Z$ (no primitivity required), one has
\[
 L(X^0\cap V_A)\subseteq \operatorname{Ann}_R(\chi_r(\mathfrak a)),
 \qquad |L(X^0\cap V_A)|\mid \ord(\pi(c_p)).
\]
In particular the order of each detected value divides the actual cuspidal order. This direction uses neither local freeness of the supersingular module as a separate input nor a computation of the complementary spectrum.
\end{lemma}
\begin{proof}
The annihilator $\mathfrak a$ acts as zero on $V_A$ by the characteristic-zero Hecke decomposition, hence on $X^0\cap V_A$ since $X^0$ is torsion-free. Hecke linearity shows that every value of $L$ on this lattice is killed by $\chi_r(\mathfrak a)$. By Emerton's optimal-subquotient theorem \cite[Theorem 4.13(i)]{EmertonOptimal}, the actual image of the cuspidal subgroup in $A$ is a free rank-one module over $\mathbb T/(\mathfrak I+\mathfrak a)$; here $Z$ is connected and $\mathfrak I$ is the classical Eisenstein ideal. Its $r$-part has order $|R/\chi_r(\mathfrak a)|$. Indeed $\mathbb T/\mathfrak I\simeq\Z/M_p\Z$, so the $r$-primary quotient is obtained by passing to $R$ and imposing the image of the actual annihilator ideal. This uses the optimal quotient of the entire selected rational spectrum; it does not require an isomorphism with a product of single-newform quotients. In a cyclic ring $R$ the ideal annihilator of $\chi_r(\mathfrak a)$ has precisely that order (including the zero and unit ideals). This proves both assertions. 
\end{proof}

\subsection{Legendre derivatives and full-modulus equivariance}
For $p$ admissible, $3\nmid p-1$. Thus the odd primes dividing $M_p$ are at least five; if $2\mid M_p$, then $p\equiv1\pmod8$, so $1728$ is ordinary. Hence every $w_j$ is an $r$-adic unit for $r\mid M_p$. Independently of whether such a prime divides $M_p$, define
\[
 H_p(T)=\sum_{i=0}^{(p-1)/2}\binom{(p-1)/2}{i}^{2}T^i,\qquad
 j(x)=256\frac{(1-x+x^2)^3}{x^2(1-x)^2}.
\]
The roots of $H_p$ are simple and in $\F_{p^2}$. For $j\in\mathcal S$ put
\[
 P_p(j)=\prod_{\substack{H_p(x)=0\\j(x)=j}} H'_p(x),
\]
where each distinct root occurs once. In particular $P_p(j)\ne0$. Write $\mathcal P_p(j)=P_p(j)^{w_j}$ and $\mathcal P_p(D)=\prod_j\mathcal P_p(j)^{n_j}$ for $D=\sum_j n_j[j]$. We shall need the following exact finite-field identity, with its sign and Frobenius factor retained:
\begin{equation}\label{eq:cm-legendre-product}
 P_p(j(x))^{w_{j(x)}}=(-1)^{h+1}H'_p(x)^6[x(1-x)]^{5-p},\qquad h=(p-1)/2.
\end{equation}
Here and below the equality is in $\F_{p^2}^\times$. To see this directly, the monic polynomial $H_p$ has simple roots permuted by $x\mapsto1-x$ and $x\mapsto1/x$, giving $H_p(1-X)=(-1)^hH_p(X)$ and $H_p(1/X)=X^{-h}H_p(X)$. At a root $x$, differentiation gives
\[
 H'_p(1-x)=(-1)^{h+1}H'_p(x),\qquad
 H'_p(1/x)=-x^{2-h}H'_p(x).
\]
The six Legendre transforms, counted with multiplicity, can be grouped into the three pairs $y,1-y$ for $y=x,1/x,1/(1-x)$. Their derivative product is $(-1)^{3(h+1)}H'_p(x)^6[x(1-x)]^{4-2h}$, which is the displayed identity. At a special vertex each distinct transform occurs $w_{j(x)}$ times, explaining the exponent on the left. In particular the identity holds for every supersingular Legendre parameter, not only for nonspecial ones.

\paragraph{Normalization.}
In the notation of \cite[Eqs.~(34)--(35)]{LecouturierHigher} (arXiv v2), the exact distinct-root product requires the sign and Frobenius factor appearing in \eqref{eq:cm-legendre-product} when compared with the fourth-power expression. We derive the identity directly, rather than using the printed product equality. The raw Legendre Hecke relation of that reference is a separate input. The norm and primary-order calculations below explicitly account for the correction factor. At a special invariant the automorphism weight is essential: the polynomial resultant in Section~3.2 of \cite{LecouturierHigher} is $256^{(p-3)/2}P_p(j)^{w_j}$, whereas the forgetful pushforward uses the distinct-root product $P_p(j)$.

\paragraph{A full-modulus comparison before normalization.}
Write $X_r=X\otimes\Z_r$ and $\widetilde e_0=\sum_j w_j^{-1}[j]\in X_r$ for every coefficient prime $r\mid M_p$ considered below. Let $v=v_r(p^2-1)$ and let $\lambda:\F_{p^2}^\times\to\Z/r^v\Z$ be surjective. In $X_r/r^vX_r$, define
\[
 V_\lambda=\sum_j\lambda(P_p(j))[j].
\]
Lecouturier's Legendre-module relation \cite[Theorem 3.15 and Eqs.~(31)--(32)]{LecouturierHigher} is stated at the full modulus $r^{v_r(p^2-1)}$ (with $N=p$ and coefficient prime $r$ in our notation). Pushing it forward by $[x]\mapsto[j(x)]$ gives, for every prime $q\notin\{2,p,r\}$,
\begin{equation}\label{eq:cm-legendre-raw-hecke}
 (T_q-q-1)V_\lambda=6(q-1)\lambda(q)\widetilde e_0
                  \pmod{r^vX_r}.
\end{equation}
Indeed the coefficient of $[j]$ in the pushforward of the logarithmic Legendre vector is the sum of the logarithms of $H'_p(x)$ over the distinct roots above $j$, and the constant Legendre vector pushes forward to $6\widetilde e_0$. The latter identity holds also at special vertices, where the fibre has $6/w_j$ elements.  

\begin{lemma}[Uniqueness in the full supersingular module]\label{lem:cm-full-uniqueness}
Let $r\mid M_p$ and $s\ge1$. Then
\[
 \bigcap_{q\notin\{2,p,r\}}\ker(T_q-q-1:X_r/r^sX_r\longrightarrow X_r/r^sX_r)
 = (\Z/r^s\Z)\widetilde e_0,
\]
where the intersection is over rational primes $q$.
\end{lemma}
\begin{proof}
For the base case $s=1$, apply \cite[Lemma 2.12]{LecouturierHigher} with the finite excluded set $\{2,p,r\}$. More explicitly, the notation $(N,p,t)$ in Sections~2--3 of that reference corresponds to $(p,r,b)$ here, where $b=v_r(M_p)\ge1$. Its full module $M$ is $X_r$, its augmentation module $M^0$ is $X_r^0$, and the image of its Eisenstein vector in $M/rM$ is the image of $\widetilde e_0$. The hypotheses for applying the module theorem are provided there by Theorem~3.1 (rank-one freeness after Eisenstein completion) and Proposition~3.2. In particular this invocation concerns the full module, not the augmentation module or a single cuspidal factor. All weights $w_j$ are units in $\Z_r$: $r\ne3$, and if $r=2$ then $p\equiv1\pmod8$, so $1728$ is ordinary. Thus $\widetilde e_0$ is integral and primitive. The Hecke action on this vector is the exact Eisenstein action, not only its reduction modulo $r$.

For $s>1$, let $z$ be annihilated by the indicated operators. By the case $s=1$, subtract a scalar multiple of $\widetilde e_0$ to obtain a vector divisible by $r$. Multiplication by $r$ identifies $X_r/r^{s-1}X_r$ with $rX_r/r^sX_r$, since $X_r$ is free. Dividing the resulting vector by $r$ therefore gives a vector annihilated by the same operators modulo $r^{s-1}$. Induction proves the containment in the asserted cyclic submodule; the opposite containment follows from the exact Eisenstein action. This argument applies to all $s$, even beyond the range $s\le v_r(M_p)$ used for normalized higher Eisenstein elements.
\end{proof}

\begin{lemma}[Full-modulus Eisenstein equivariance]\label{lem:cm-raw-equivariance}
For $r\mid M_p$ and $v=v_r(p^2-1)$, let $G_r=\Z/r^v\Z$ and choose the full logarithm $\lambda$ above. For any $D\in X^0$, put $W_r(D)=\lambda(\mathcal P_p(D))=\langle D,V_\lambda\rangle$. Extend $W_r$ to $X_r^0$ by the pairing with $V_\lambda$. If $H$ is a full Hecke operator and $\epsilon(H)$ its Eisenstein eigenvalue, Eq.~\eqref{eq:cm-raw-equivariance} holds. In particular the conclusion does not require the construction of higher Eisenstein elements or a normalized functional.
\end{lemma}
\begin{proof}
Let $\widetilde{\mathbb T}_r$ be the full Hecke algebra over $\Z_r$, acting on $X_r$. The characteristic-zero Hecke identification on the degree-zero summand identifies its restricted algebra with $\mathbb T\otimes\Z_r$ (both are generated by the same Hecke operators); in particular the restriction map is surjective. Denote by $\epsilon:\widetilde{\mathbb T}_r\to\Z_r$ its Eisenstein character (action on $\widetilde e_0$); it sends $T_q$ to $q+1$ for $q\ne p$ and $U_p$ to $1$. Thus $\epsilon(H)\bmod r^b=\chi_r(H|_{X_r^0})$, first on the Hecke generators and hence on the entire algebra. Every $H$ is self-adjoint for the weighted pairing.

For each $H\in\widetilde{\mathbb T}_r$ and prime $q\notin\{2,p,r\}$, the commutativity of the Hecke algebra and \eqref{eq:cm-legendre-raw-hecke} give
\[
 (T_q-q-1)(H-\epsilon(H))V_\lambda
 =6(q-1)\lambda(q)(H-\epsilon(H))\widetilde e_0=0
\]
in $X_r/r^vX_r$. Lemma~\ref{lem:cm-full-uniqueness}, applied with $s=v$, implies
\[
 (H-\epsilon(H))V_\lambda\in G_r\widetilde e_0.
\]
Pair with $D\in X^0$, using self-adjointness and $\langle D,\widetilde e_0\rangle=0$. We obtain the exact full-modulus relation
\begin{equation}\label{eq:cm-raw-equivariance}
 W_r(HD)=\epsilon(H)W_r(D)\quad\text{in }G_r.
\end{equation}
There is no division by $2$ in this argument.
\end{proof}

\begin{corollary}[Detection of a bounded primary order]\label{cor:cm-capped-detection}
Let $A$ be an optimal quotient associated to a rational Hecke spectrum $V_A$, and $D\in X^0\cap V_A$. If the $r$-primary order of $\mathcal P_p(D)$ is $r^s$ with $r^b\Vert M_p$ and $s\le b$, then $r^s\mid\ord(\pi(c_p))$.
\end{corollary}
\begin{proof}
Write $c=v_r(\ord(\pi(c_p)))\le b$. If $c=b$ there is nothing to prove. If $c<b$, Emerton's quotient formula in the proof of Lemma~\ref{lem:cm-direct-primary} gives an element of the selected annihilator whose Eisenstein value generates the ideal $r^c(\Z/r^b\Z)$. Lift it to a full Hecke operator $H$; its exact Eisenstein eigenvalue has valuation $c$, and $HD=0$. Lemma~\ref{lem:cm-raw-equivariance} then gives $\epsilon(H)W_r(D)=0$ in $\Z/r^v\Z$. As $W_r(D)$ has additive order $r^s$, we obtain $s\le c$. This proof does not require primitivity, local freeness or the construction of the normalized functional.
\end{proof}

\section{CM isogenies and uniform cuspidal survival}\label{sec:cm-CMsurvival}
We now apply the Hecke-module criterion to a collection of class-number-three orders. The same weighted arithmetic proof handles the moving family and five other cubic Artin conductors. For the rest of this section $J$ denotes a rational singular modulus rather than a Jacobian.
Let $d$ range over $11$, $19$, $27$, $43$, $67$, and $163$. Put $K=\Q(\sqrt{-d})$, and let $\OO$ be its order of discriminant $-d$. The order has class number one, its only units are $\pm1$, and $2$ is inert and prime to its conductor. Its rational singular modulus $J$ is given in the table below (the standard class-number-one singular moduli). The order $\OO'=\Z+2\OO$ has discriminant $-4d$ and class number three, by the ring class number formula \cite[Theorem 7.24]{CoxRing}. Each nontrivial character of its class group is primitive and cubic. The two such characters induce the same Artin representation, of conductor $4d$.
\begin{center}
\begin{tabular}{rr}
\toprule
$d$&$J=j(\OO)$\\
\midrule
11&$-32768$\\
19&$-884736$\\
27&$-12288000$\\
43&$-884736000$\\
67&$-147197952000$\\
163&$-262537412640768000$\\
\bottomrule
\end{tabular}
\end{center}
All three degree-two quotients of the CM curve of invariant $J$ have endomorphism order $\OO'$. Indeed, at the inert prime $2$ there is no stable line in the rank-one $\OO/2\OO$ module, so every index-two quotient goes down to the order of index two; the endomorphism order away from $2$ is unchanged. Each class of $\OO'$ has a unique ascending quotient of degree two (the enlargement of the corresponding invertible lattice by $\OO$). All ascending targets have invariant $J$, because the parent class number is one. Duality and the units $\pm1$ identify the three descending targets with these three classes. Consequently their class polynomial is $\Phi_2(J,Y)$, where the classical modular polynomial is (see also the tables in \cite{SutherlandModPolys})
\begin{align*}
\Phi_2(X,Y)={}&X^3+Y^3-X^2Y^2+1488XY(X+Y)\\
 &-162000(X^2+Y^2)+40773375XY\\
 &+8748000000(X+Y)-157464000000000.
\end{align*}
In particular $\Phi_2(0,Y)=(Y-54000)^3$ and $\Phi_2(1728,Y)=(Y-1728)(Y-287496)^2$. Exact integer factorizations show that every prime divisor of the four integers
\[
 J,\qquad J-1728,\qquad J-54000,\qquad J-287496
\]
is at most $4d$. Also $1728-J=|D_K|s^2$ for some integer $s$, with $D_K$ the fundamental discriminant of $K$ ($D_K=-3$ when $d=27$, and $D_K=-d$ otherwise). The finite integer tests are recorded and reproduced in Appendix~\ref{app:cm-certificates}.

\begin{lemma}[Toric periods and rational spectral support]\label{lem:cm-toric-support}
Assume the hypotheses of \cite[Proposition 4.2.2]{StudniaVtwo} for a primitive cubic ring class character $\psi$ of an imaginary quadratic order whose discriminant is prime to the inert level $p$. Let $g$ be the theta series of this same character, and select $\mathcal F$ by the central values against $g$ as in Section~\ref{sec:cm-cubic}. Write $\mathbb T_\Q=\mathbb T\otimes_\Z\Q$. Fix a reduction place as in Proposition 4.2.5 of that reference. For $i=0,1,2$ let $D_i\in X$ be the sum of the reduced CM points, counted with multiplicity, in the class-character coset of value $\omega_3^i$, where $\omega_3$ is a primitive cube root of unity. Then $D_i-D_j\in X^0$ and, for the selected spectrum of Section~\ref{sec:cm-cubic},
\begin{equation}\label{eq:cm-toric-span}
 V_{\mathcal F}=\mathbb T_\Q(D_0-D_2)+\mathbb T_\Q(D_1-D_2).
\end{equation}
In particular the differences belong to the saturated lattice $X^0\cap V_{\mathcal F}$, without any reduction of individual Hecke projectors modulo an auxiliary prime. Moreover, nonvanishing of $L(f,g,1)$ holds for \emph{every} conjugate of any selected newform, and is equivalent to a nonzero projection of at least one of $D_0-D_2,D_1-D_2$ onto its characteristic-zero eigenline.
\end{lemma}
\begin{proof}
Choose a CM base point of the specified order, its reduction $E_*$, and $R_*=\operatorname{End}(E_*)$. By \cite[Proposition 4.2.5]{StudniaVtwo}, the embedding of the order in $R_*$ is optimal and the vertex $[E']$ corresponds to the right ideal class of $\operatorname{Hom}(E_*,E')$. The commutative diagram there identifies the reduction indexed by $I$ with $\overline I R_*$, whereas the map of Proposition 4.2.2 is $I\mapsto I R_*$. These conventions differ by inversion in the class group. Translating the base class multiplies a toric vector by a nonzero character value.

We use the divisor action, rather than the unweighted action on coordinate functions. In the adelic right-ideal model the prime-to-$p$ Hecke double coset at $q$ enumerates the $q+1$ cyclic subgroups of the corresponding supersingular curve, equivalently the index-$q$ lattices in its two-dimensional $q$-adic Tate space. In this model a basis vector is carried to the formal sum of its neighbors, with multiplicity. This is the Brandt action on the formal class sums in the proof of Studnia's Proposition 4.2.2; see also \cite[Sections 1--5]{GrossHeights}. Explicitly, writing $b_{ji}$ for the number of kernels from $E_i$ to $E_j$, duality gives $w_jb_{ji}=w_ib_{ij}$ by counting isogenies with specified target. The function model uses the measure proportional to $1/w_j$; sending $[E_j]$ to the delta function multiplied by $w_j$ intertwines the actions by this equality. Thus the weighted adjointness of the divisor action corresponds to self-adjointness in the period formula. The degree-zero simultaneous eigenspaces are the one-dimensional lines indexed by normalized prime-level newforms, with Hecke idempotents independent of the choice of positive invariant pairing.

Now the two nontrivial characters give, up to inversion and translation,
\[
 v=D_0+\omega_3D_1+\omega_3^2D_2,\qquad
 v'=D_0+\omega_3^2D_1+\omega_3D_2.
\]
The cosets have equal cardinality, so both vectors have degree zero. The proof of Studnia's Proposition 4.2.2, using the explicit Waldspurger formula \cite{CST}, not just its existential statement, identifies zero projection of $v$ on the eigenline of $f$ with zero $L(f,g,1)$. The same applies to $v'$ since the inverse character induces the same Artin representation. Thus all projections outside the selected Galois-stable set vanish. Over $\Q(\omega_3)$, their span equals the span of $D_0-D_2,D_1-D_2$, since $v=(D_0-D_2)+\omega_3(D_1-D_2)$ and $v'=(D_0-D_2)+\omega_3^2(D_1-D_2)$ and $\omega_3^2-\omega_3\ne0$.

Here is an explicit descent of the zero/nonzero predicate. Let $L$ be a finite Galois number field splitting the rational Hecke algebra and containing $\omega_3$. For a normalized newform $f$, let $e_f\in\mathbb T_\Q\otimes_\Q L$ be the characteristic-zero idempotent of its eigencharacter. Strong multiplicity one and the absence of oldforms give distinct characters even on the prime-to-$p$ Hecke operators; thus the lines and their projections are the ones in Studnia's formula. In particular the idempotents can be defined over $L$, and $\sigma(e_f)=e_{f^\sigma}$ for $\sigma\in\Gal(L/\Q)$. The two character vectors give the same central-value zero criterion, since inversion of a cubic character leaves its induced representation unchanged. Inverting the displayed two-by-two change of basis therefore gives
\[
 L(f,g,1)=0\quad\Longleftrightarrow\quad e_f(D_0-D_2)=e_f(D_1-D_2)=0.
\]
The right-hand predicate is Galois invariant because the two divisors have rational coefficients. This proves the asserted nonvanishing for all conjugates without any assumption about the Galois action on unnormalized complex $L$-values. Finally a semisimple Hecke module generated by two vectors consists exactly of the eigenlines on which at least one of their projections is nonzero. Applying this over $L$ and descending by faithful scalar extension proves \eqref{eq:cm-toric-span}. The differences are actual integral divisors, so membership in the saturated lattice follows by intersection rather than by an integral eigenprojection.
\end{proof}

\begin{lemma}[CM spectral support with multiplicities]\label{lem:cm-spectral}
Suppose $p$ is admissible and inert in $K$. Let $j_1,j_2,j_3$ be the reductions, counted with multiplicities, of the singular moduli of the order of discriminant $-4d$. Their multiset is exactly the multiset of invariants of the three degree-two quotients of the reduced parent of invariant $J$. For the quotient selected by its nontrivial cubic ring class character,
\[
 [j_i]-[j_j]\in V_{\mathcal F}\cap X^0\qquad (i,j\in\{1,2,3\}).
\]
If $p>4d$, the vertices are distinct and nonspecial and the quotient is nonzero.
\end{lemma}
\begin{proof}
Inert CM reduction gives a supersingular parent, with potentially good reduction. Work over a finite extension with good reduction and all its two-torsion defined. Reduction on the finite \'etale two-torsion is a bijection on geometric lines, and quotient by each line commutes with reduction. The characteristic-zero parent has only the units $\pm1$, and its three quotients represent the three distinct classes of the order of discriminant $-4d$. Thus the reduced multiset counts each of these three lines once, even when two quotient invariants coincide or the special fibre has extra automorphisms. Each character coset has one element, so Lemma~\ref{lem:cm-toric-support} gives the asserted differences without any injectivity assumption. When $p>4d$, Studnia's Corollary 4.2.7 separates the singular moduli, and the factor tests above exclude special vertices. In this range the differences are nonzero. The weighted norm identity below gives the relevant nonzero difference more generally.
\end{proof}

\begin{lemma}[A Frobenius-adapted Legendre parameter]\label{lem:cm-square}
In the setting of Lemma~\ref{lem:cm-spectral}, assume only that $J\not\equiv0\pmod p$. There is a Legendre parameter $x$ of the reduced parent with $x^p=1-x$, and
\begin{equation}\label{eq:cm-cubic}
\begin{gathered}
 t_p=x(1-x)=x^{p+1}\in\F_p^\times\setminus\{1\},\\
 Q_J(t_p)=0,\qquad Q_J(T)=T^3+(J/256-3)T^2+3T-1.
\end{gathered}
\end{equation}
The parameter $t_p$ is an eighth power in $\F_p^\times$, and $x$ is a square in $\F_{p^2}^\times$. If $J\not\equiv1728\pmod p$, then $t_p$ is the unique root of $Q_J$ in $\F_p$. If $J\equiv1728\pmod p$, take $x=1/2$ and $t_p=1/4$.
\end{lemma}
\begin{proof}
First assume the reduced parent is nonspecial. The Legendre formula gives $J=256(1-t)^3/t^2$, where $t=x(1-x)$. The discriminant of $Q_J$ is $(J/256)^2(J-1728)/64$. The identity $1728-J=|D_K|s^2$ and inertness make it a nonzero nonsquare modulo $p$. The Frobenius permutation of the three distinct roots is a transposition, so there is a unique rational root. All six Legendre parameters lie in $\F_{p^2}$ by supersingularity. Choose one above $t_p$; if it belonged to $\F_p$, all six transforms and all three roots would belong to $\F_p$, a contradiction. Thus $x^p=1-x$. If the parent instead has invariant $1728$, the parameter $x=1/2$ is supersingular, satisfies $x^p=1-x$, and has $t_p=1/4$. The cubic may then have a repeated root, which causes no problem. In either case $t_p\ne0,1$ because $p>3$ and $Q_J(0)=-1$, $Q_J(1)=J/256\ne0$. By Auer--Top \cite[Proposition 3.1]{AuerTop} (who also credit Brock's earlier treatment \cite{Brock}, cited there), $-x\in(\F_{p^2}^\times)^8$, so taking norms gives
\begin{equation}\label{eq:cm-eighth-power}
 t_p=\Nm_{\F_{p^2}/\F_p}(-x)\in(\F_p^\times)^8.
\end{equation}
Also $x$ is a square because $-1$ is a square in $\F_{p^2}$. This includes the special parent case.
\end{proof}

\begin{lemma}[Exact weighted identity under a two-isogeny]\label{lem:cm-cancellation}
Let $x$ be as in Lemma~\ref{lem:cm-square}. In order, put
\begin{equation}\label{eq:cm-three-ratios}
 u_1=x,\qquad u_2=1-x,\qquad u_3=\frac{x}{x-1}.
\end{equation}
For each $u=u_i$, choose $z^2=u$ in $\F_{p^2}$ and put $v=((1-z)/(1+z))^2$. The invariants $j_i=j(v)$ are those of the three degree-two quotients of the parent, counted with multiplicity. For each such pair $(u,v)$,
\begin{equation}\label{eq:cm-exact-isogeny-correction}
 \frac{\mathcal P_p(j(v))}{\mathcal P_p(J)}
 =\frac{4u^{(p+1)/2}}{(1-u)^{p+1}}.
\end{equation}
The formula holds also at special vertices and is independent of the square-root choice.
\end{lemma}
\begin{proof}
The Legendre curve $Y^2=X(X-1)(X-x)$ has Hasse invariant $(-1)^{(p-1)/2}H_p(x)$ for the invariant differential $dX/(2Y)$. The standard quotient by $(0,0)$ (cf. \cite[proof of Proposition 3.1]{AuerTop}) has equation
\[
 Y^2=X\bigl(X^2+2(1+x)X+(1-x)^2\bigr).
\]
Its nonzero roots are $-(1+z)^2$ and $-(1-z)^2$, where $z^2=x$. The normalized parameter is $x'=((1-z)/(1+z))^2$. The quotient map with coordinates $X\mapsto X-(1+x)+x/X$, $Y\mapsto Y(1-x/X^2)$ pulls the target differential back to $dX/(2Y)$, as is seen by differentiating its first coordinate. Rescaling the quotient to Legendre form pulls the normalized differential back to $c$ times the original, with $c^2=-(1+z)^2$. All these scalars lie in $\F_{p^2}$ by Lemma~\ref{lem:cm-square}. The derivative comparison is also closely related to \cite[Theorem 3.11]{LecouturierHigher}. We retain a direct differential calculation to include special vertices. The Hasse invariant, evaluated on a nonvanishing differential, is homogeneous of degree $1-p$ in that differential and is functorial for prime-to-$p$ isogenies with the target differential pulled back to the source. This follows from the commutation of relative Verschiebung with such isogenies. On the open cover $z^2=x$ with $z(1-z)(1+z)\ne0$ and with a choice of square root of $-1$, the relation therefore reads $H_p(x)=c^{p-1}H_p(x')$ as an identity of functions (not merely an equality at supersingular points). Differentiating along this cover at the supersingular point kills the term containing the derivative of $c$. Hence
\[
 \frac{H'_p(x')}{H'_p(x)}=c^{-(p-1)}\left(\frac{dx'}{dx}\right)^{-1},\qquad
 \frac{dx'}{dx}=-\frac{2(1-z)}{z(1+z)^3}.
\]
Also $R=x'(1-x')/(x(1-x))=4(1-z)/(z(1+z)^5)$. The weighted identity applies whether or not either invariant is special. The sign in Eq.~\eqref{eq:cm-legendre-product} cancels in the ratio, and that identity gives
\[
 \frac{\mathcal P_p(j(x'))}{\mathcal P_p(J)}
 =c^{-6(p-1)}(dx'/dx)^{-6}R^{5-p}
 =c^{-6(p-1)}R^{1-p}\frac{4x}{(1-x)^2}.
\]
Since $c^6R=-4(1-x)/z$ and $4\in\F_p^\times$, the last expression simplifies to
\[
 \left(\frac{-4(1-x)}{z}\right)^{1-p}\frac{4x}{(1-x)^2}
 =\frac{4x z^{p-1}}{(1-x)^{p+1}}
 =\frac{4x^{(p+1)/2}}{(1-x)^{p+1}}.
\]
For nonspecial vertices the derivative comparison can also be obtained from \cite[Theorem 3.11]{LecouturierHigher} by taking the parent parameter $1-x$ there and using the reciprocal derivative relation and \eqref{eq:cm-legendre-product}. The derivative mechanism itself is thus not new.

For the other two kernels, change the coordinate on the parent by $X\mapsto1-X$ and by $X\mapsto(X-x)/(1-x)$, respectively. These markings put the chosen kernel at zero and give parameters $1-x$ and $x/(x-1)$. Both parameters have square roots in $\F_{p^2}$, since $1-x=x^p$ and $-1$ are squares there. All three applications use the same weighted value of the parent. Replacing $z$ by $-z$ replaces $v$ by $1/v$, so its invariant and weighted value do not change. This proves \eqref{eq:cm-exact-isogeny-correction} for all three kernels.
\end{proof}

\begin{lemma}[Weighted norm identity on the Frobenius-invariant CM divisor]\label{lem:cm-norm-contrast}
In the setting of Lemma~\ref{lem:cm-square}, label the descendants $j_1,j_2,j_3$ in the order of Eq.~\eqref{eq:cm-three-ratios}, retaining repetitions. Then $j_1^p=j_2$, $j_3^p=j_3$, and $D_+=[j_1]+[j_2]-2[j_3]$ lies in $X^0\cap V_{\mathcal F}$ and is fixed by Frobenius. One has the exact identities
\begin{equation}\label{eq:cm-norm-contrast}
 \mathcal P_p(D_+)=\frac{\mathcal P_p(j_1)\mathcal P_p(j_2)}{\mathcal P_p(j_3)^2}=t_p^{-3}\quad\text{in }\F_p^\times,
\end{equation}
\begin{equation}\label{eq:cm-square-contrast}
 \left(\frac{\mathcal P_p(j_1)}{\mathcal P_p(j_3)}\right)^2=t_p^{-3}.
\end{equation}
In particular $D_+\ne0$ and its weighted product has order $o_p=\ord_{\F_p^\times}(t_p)>1$. For nonspecial vertices this is exactly the unweighted identity.
\end{lemma}
\begin{proof}
The Frobenius transform of the Legendre curve of parameter $x$ has parameter $1-x$. The change of coordinate $X\mapsto1-X$ (with the corresponding scaling of $Y$) identifies it with the original curve, exchanging the kernel lines at $X=0,1$ and preserving the kernel line at $X=x$ under transport. Therefore the quotient invariants exchange the first two labels and fix the third. This reasoning is on the three kernel lines before taking invariants, and so does not use distinctness. Since the Hasse polynomial and the Legendre $j$-map are defined over $\F_p$ and $w_{j^p}=w_j$, we have $\mathcal P_p(j^p)=\mathcal P_p(j)^p$. Write $R_i=\mathcal P_p(j_i)/\mathcal P_p(J)$ and $t=t_p$. By \eqref{eq:cm-exact-isogeny-correction},
\[
 R_1R_2=\frac{16t^{(p+1)/2}}{t^2}=\frac{16}{t},
 \qquad R_1^2=\frac{16x^{p+1}}{(1-x)^{2(p+1)}}=\frac{16}{t}.
\]
Here $t^{(p-1)/2}=1$ by \eqref{eq:cm-eighth-power}. In particular $R_1=R_2$; this equality of derivative products does not assert equality of the two quotient invariants. For $u_3=x/(x-1)$, its norm is one and $1-u_3=1/(1-x)$ has norm $1/t$. Thus
\[
 R_3^2=\frac{16u_3^{p+1}}{(1-u_3)^{2(p+1)}}=16t^2.
\]
Dividing the two expressions by $R_3^2$ proves both identities directly. Lemma~\ref{lem:cm-spectral} supplies the spectral containment. As $3\nmid p-1$ and $t_p\ne1$, the right side is not one and has order $o_p$. The identity thus proves $D_+\ne0$ even when reductions collide.
\end{proof}

\begin{theorem}[Uniform quantitative survival]\label{thm:cm-survival}
In the setting of Lemma~\ref{lem:cm-square}, let $o_p=\operatorname{ord}(t_p)$ and $m_p=\operatorname{ord}(\pi(c_p))$. Then
\[
 m_p>1,\qquad o_p\mid m_p,\qquad
 m_p\ge\frac{\log(p/8)}{\log(3-J/256)}.
\]
Moreover, if $k=v_2(o_p)>0$, then $2o_p\mid m_p$.
\end{theorem}
\begin{proof}
Use the single Frobenius-invariant divisor $D_+$ of Lemma~\ref{lem:cm-norm-contrast}. Its weighted product has order $o_p$ by \eqref{eq:cm-norm-contrast}. The eighth-power property \eqref{eq:cm-eighth-power} and $3\nmid p-1$ give $o_p\mid M_p$: every odd prime of $o_p$ is at least five, and its $2$-part has exponent at most $\max(0,v_2(p-1)-3)$. Thus Corollary~\ref{cor:cm-capped-detection} detects every primary part of $o_p$ in $m_p$, giving $o_p\mid m_p$. Since $t_p\ne1$, we obtain $m_p>1$. No normalized higher Eisenstein element, dyadic normalization, or exact complementary-lattice computation enters this proof. The same argument gives $o_p\mid\ord(\pi_+(c_p))$ for the optimal quotient of just the selected $T_p=+1$ spectrum, since $D_+$ is Frobenius invariant. Its rank stability follows from the same Studnia theorem for this Galois-stable subset. The positive-sign quotient alone therefore suffices for integrality; no claim is made that it retains the additional factor two proved below.

For the additional factor two when $k>0$, put $D=[j_1]-[j_3]$. This divisor belongs to $X^0\cap V_{\mathcal F}$ by Lemma~\ref{lem:cm-spectral}. By \eqref{eq:cm-square-contrast}, the square of its weighted product has $2$-primary order $2^k$, so the product itself has $2$-primary order $2^{k+1}$. The eighth-power property gives $k+1\le b=v_2(M_p)$. Applying Corollary~\ref{cor:cm-capped-detection} with $r=2$ gives $2^{k+1}\mid m_p$. Together with the odd parts this proves $2o_p\mid m_p$. This extra factor is not required for nonvanishing.

Put $B=3-J/256>3$. The cubic $T^3-BT^2+3T-1$ has negative discriminant and a unique real root $\beta\in(1,B)$, by its signs at $1$ and $B$. The complex conjugate pair has absolute value $\beta^{-1/2}<1$, so none of its roots is a root of unity. The nonzero integer $\operatorname{Res}(Q_J,T^{o_p}-1)$ is divisible by $p$. Its absolute value is less than $8B^{o_p}$ by the three root bounds. Thus $o_p\ge\log(p/8)/\log B$, proving the claim.
\end{proof}

\begin{theorem}[Eisenstein-local central nonvanishing from one CM divisor]\label{thm:cm-single-factor}
In the six CM settings of Lemma~\ref{lem:cm-square}, suppose $p$ is admissible and inert in $K$, with $J\not\equiv0\pmod p$. Write $o_p=\ord_{\F_p^\times}(t_p)$. For every rational prime $r\mid o_p$, there is a rational newform orbit $i$ of weight two and level $p$, with coefficient field $K_i$, and a prime $\mathfrak r$ of $\mathcal O_{K_i}$ over $r$, such that for a representative $f_i$ one has
\[
 a_p(f_i)=1,\qquad L(f_i^\sigma,g,1)\ne0\quad\text{for every conjugate }f_i^\sigma,
\]
\[
 a_q(f_i)\equiv q+1\pmod{\mathfrak r}\qquad(q\ne p\text{ prime}).
\]
The actual cuspidal image in its optimal quotient $A_i$ has order divisible by $r$. If the cubic Artin representation in the residual realization setting of Section~\ref{sec:cm-cubic} is the representation attached to this $g$, then this single quotient suffices to prove $j(F)\in\Z$. In particular, the integrality assertion for every such $p$ does not require an exact computation of the full selected spectrum, the full cuspidal order, or a separate local-freeness argument beyond the cited full-module uniqueness theorem.
\end{theorem}
\begin{proof}
Use the single integral divisor $D_+=[j_1]+[j_2]-2[j_3]$ of Lemma~\ref{lem:cm-norm-contrast}. Put $U_+=\mathbb T_\Q D_+$, a rational Hecke submodule of $X^0\otimes\Q$. By Lemma~\ref{lem:cm-toric-support}, it is supported on selected eigenlines. More precisely, it is the whole selected $T_p=1$ spectrum: the differences of the three CM vertices are spanned over $\Q$ by $D_+$ and $D_-=[j_1]-[j_2]$, with no independence assertion when reductions collide, and Frobenius fixes $D_+$ and negates $D_-$. The Hecke operators commute with Frobenius, so \eqref{eq:cm-toric-span} splits into their two generated submodules, in the $+1$ and $-1$ eigenspaces respectively. Only the containment in the positive selected spectrum is needed below.

We now extract an individual orbit without using the exact-order or full-survival theorem. The eighth-power assertion of Lemma~\ref{lem:cm-square} and $3\nmid p-1$ show $o_p\mid M_p$, so $r\mid M_p$. In particular the weights $w_j$ are $r$-adic units. Put $v=v_r(p^2-1)$ and choose a full logarithm $\lambda:\F_{p^2}^\times\twoheadrightarrow\Z/r^v\Z$ as in Section~\ref{sec:cm-eisenstein}. By \eqref{eq:cm-norm-contrast}, the raw logarithm $W_r(D_+)=\lambda(\mathcal P_p(D_+))=\lambda(t_p^{-3})$ is nonzero. In fact its additive order is exactly the $r$-part of $o_p$. Write $\mathfrak a_+=\operatorname{Ann}_{\mathbb T}(U_+)$ and $\mathfrak m_r=\ker(\mathbb T\to\F_r)$ for the Eisenstein character reduced modulo $r$.

For $a\in\mathfrak a_+$ choose a lift $H$ in the full Hecke algebra acting on $X_r$ as in the proof of Lemma~\ref{lem:cm-raw-equivariance}. Then $HD_+=0$, and the full-modulus equivariance \eqref{eq:cm-raw-equivariance} gives
\[
 \epsilon(H)W_r(D_+)=0\quad\text{in }\Z/r^v\Z.
\]
Because the second factor is nonzero, $\epsilon(H)$ is divisible by $r$. Its reduction is the Eisenstein value of $a$ modulo $r$; hence $\mathfrak a_+\subseteq\mathfrak m_r$. This step uses the full-modulus functional of Lemma~\ref{lem:cm-raw-equivariance} without normalizing it.

Let $I_i$ be the annihilator in $\mathbb T$ of the individual rational newform factor indexed by $i$ in $U_+$. Characteristic-zero semisimplicity gives $\mathfrak a_+=\bigcap_{i\subset U_+} I_i$. The product of these ideals is contained in their intersection. Since $\mathfrak m_r$ is prime, there is an index $i$ with $I_i\subseteq\mathfrak m_r$. The quotient $\mathbb T/I_i$ is the order in $K_i$ generated by the Hecke eigenvalues of $f_i$; the ring of integers of $K_i$ is integral over it. Lying over gives a prime $\mathfrak r$ of $\mathcal O_{K_i}$ above the image of $\mathfrak m_r$, with the claimed congruences. All these statements use characteristic-zero eigencharacters and integral annihilator ideals; no integral decomposition of the supersingular lattice into individual eigenlines is asserted.

The sign $a_p(f_i)=1$ follows from $U_+\subseteq (X^0\otimes\Q)^{T_p=1}$. Lemma~\ref{lem:cm-toric-support} gives the claimed nonvanishing for every conjugate. Since $I_i+\mathfrak I\subseteq\mathfrak m_r$, Emerton's optimal-subquotient theorem as in Lemma~\ref{lem:cm-direct-primary} shows that the cuspidal image in the actual optimal quotient $A_i$ has order divisible by $r$. If the cubic Artin representation arises from $F$ as in Section~\ref{sec:cm-cubic}, apply Proposition~\ref{prop:cm-stability} to this one rational orbit, followed by Corollary~\ref{cor:cm-integrality}. Thus $j(F)$ is integral. Since $t_p\ne1$, there is always at least one $r\mid o_p$ in the six settings. This deduction uses only the raw Hecke and CM norm inputs together with Studnia's toric-period and rank-zero theorems.
\end{proof}

\section{Moving-family integrality and isogeny rigidity}\label{sec:cm-isogeny}
\begin{corollary}\label{cor:cm-moving-integral}
Let $p$ be admissible, $E_b$ a reference curve as in Theorem~\ref{thm:cm-main}, and $F[p]\simeq E_b[p]$. Then $j(F)\in\Z$.
\end{corollary}
\begin{proof}
The residual-image calculation and cubic Artin conductor of the moving family are those in \cite[Proposition 4.1.5, Corollary 4.1.6 and Lemma 4.2.1]{StudniaVtwo}: the Cartan field is $\Q(\sqrt{-3})$, the inertia index is three, and the weight-one form comes from the order of discriminant $-108$. Its parent is $J=-12288000=-2^{15}\cdot3\cdot5^3$. Thus $J\not\equiv0\pmod p$ for every admissible prime. Theorem~\ref{thm:cm-single-factor} applies at every such level, including $p=23$ with $t_p=1/4$. No finite exceptional-prime calculation, or appeal to Studnia's finite integrality range, is needed. The subsequent integral comparison also treats level $23$ directly, using a common Atkin--Lehner sign.
\end{proof}

We prove the integral comparison independently of the preceding cuspidal-torsion argument. Normalize both curves by the same quadratic twist so that the reference equation is $y^2=x^3+b$ with $b=\pm p^{\alpha(p)}$ chosen to satisfy $b\equiv1\pmod4$. The conductor calculation already appears in \cite[proof of Corollary 4.3.4]{StudniaVtwo}; we recall it uniformly. The displayed integral equation has discriminant $-432b^2$ and is minimal at $2,3,p$, since the respective discriminant valuations are $4,3,2\alpha(p)$, all less than $12$. At $2$, translate $y$ by $1$; the resulting coefficients satisfy $v_2(a_6)\ge2$, $b_8=0$, and $b_6=4b$ has valuation $2$. Tate's algorithm gives type IV, so Ogg's formula gives conductor exponent $4+1-3=2$. At $3$ we have $b\equiv\pm4\pmod9$. Translate $x$ by $u\in\{1,-1\}$ chosen so that $u^3+b\equiv0\pmod3$; the new $a_6=u^3+b$ has valuation exactly one, giving type II and conductor exponent $3+1-1=3$. At $p>3$, the reference has bad potentially good reduction, hence exponent two. At all other primes the discriminant is a unit. These applications of Tate's algorithm and Ogg's formula \cite[Chapter IV, Section 9]{Silverman2} prove that the normalized reference has conductor $108p^2$ for every admissible $p$. If $j(F)$ is integral, both curves are potentially good at every prime. At a prime $q\ne p$, the finite inertia image on the $p$-adic Tate module of a potentially good elliptic curve has order divisible only by $2,3$. Reduction modulo $p$ preserves the dimension of invariants for each ramification subgroup, by averaging over its finite image of order prime to $p$. Thus the two Artin conductor exponents agree at every $q\ne p$ (cf. \cite[Proposition 2.1.4]{StudniaVtwo}). At $p$ the common residual image has index-three Cartan inertia, so both curves have bad potentially good reduction by \cite[Proposition 2.1.2]{StudniaVtwo}; the conductor exponent is two since $p>3$. Consequently both conductors equal $108p^2$ and both curves have additive reduction at $2,3,p$. This argument does not use a central-value nonvanishing hypothesis or the exceptional-prime theorem.

\begin{lemma}[A projected relative character]\label{lem:cm-relative}
Suppose $E_b[p]\simeq F[p]$ in this normalized integral setting. There is an anticyclotomic additive character $\theta:G_K\to\F_p$, for $K=\Q(\sqrt{-3})$, with the following properties:
\begin{enumerate}
\item It is unramified away from $p$, with conductor dividing $p^2\OO_K$. If nonzero, it induces a surjection from $(\OO_K/p^2\OO_K)^\times/(\Z/p^2\Z)^\times$ whose kernel has order $p+1$.
\item For every common good split prime $q<p^2/16$ its value at either Frobenius over $q$ is zero.
\item If $\theta=0$, then at every common good split prime $q$ one has $a_q(E_b)\equiv a_q(F)\pmod{p^2}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose bases identifying the residual representations and write the relative mod-$p^2$ difference as
\[
 \rho_{F,p^2}(g)\rho_{E_b,p^2}(g)^{-1}=1+pc(g)\pmod{p^2}.
\]
Equal cyclotomic determinants give $c(g)\in\mathfrak{sl}_2(\F_p)$. Matrix multiplication gives the cocycle relation for conjugation by the common residual representation. Identify the residual space with $\F_{p^2}$, and let $m_a$ denote multiplication by $a$ and $\tau(x)=x^p$. Then
\[
 \mathfrak{sl}_2(\F_p)=U_0\oplus U_1,\quad
 U_0=\{m_a:a+a^p=0\},\qquad U_1=\{m_b\tau:b\in\F_{p^2}\}.
\]
Both summands are stable under conjugation by the residual normalizer: a multiplication $m_s$ acts on $m_b\tau$ by replacing $b$ by $bs/s^p$, and conjugation by $\tau$ replaces the coefficient by its $p$th power. The first line is fixed by the Cartan and negated by the other coset. Thus only the projected cocycle, not the entire relative deformation, is required to be an additive character on $G_K$. Projecting the cocycle to this line and identifying it with $\F_p$ therefore gives a cocycle with values in the quadratic sign representation. Its restriction $\theta$ to $G_K$ is a homomorphism, and the cocycle identity gives $\theta(\sigma g\sigma^{-1})=-\theta(g)$ for $g\in G_K$ and $\sigma\notin G_K$. At any prime away from $p$, both curves are potentially good, so their inertia images on mod-$p^2$ torsion have orders prime to $p$ (the orders of the finite potentially good inertia groups have only the prime factors $2,3$). Their joint image has prime-to-$p$ order and the additive character vanishes on inertia there. At the inert prime over $p$, local reciprocity and $(1+p\OO_{K,p})^p=1+p^2\OO_{K,p}$ bound the conductor by $p^2\OO_K$. For the global step, use the ray class exact sequence (\cite[Chapter VI]{Neukirch})
\[
 \OO_K^\times\longrightarrow(\OO_K/p^2\OO_K)^\times
 \longrightarrow\operatorname{Cl}_{p^2\OO_K}(K)
 \longrightarrow\operatorname{Cl}(K)\longrightarrow1.
\]
The last class group is trivial. The character is unramified off $p$ with the stated conductor bound, hence factors through the ray class group. Complex conjugation fixes the classes of rational local units at the inert prime $p$, and anticyclotomy gives their images equal to their negatives. They are therefore killed, since $p$ is odd. The ray class map already kills global units. Consequently the pulled-back character factors through the quotient of local units in the statement (no quotient by global units is needed for the kernel count). The numerator has order $(p^2-1)p^2$ and the denominator order $(p-1)p$, so the quotient has order $p(p+1)$. A nonzero homomorphism to $\F_p$ is surjective and has kernel of order $p+1$.

At a common good split prime $q$, the residual Frobenius is a Cartan multiplication $m_b$. The relative trace formula is
\[
 a_q(F)-a_q(E_b)\equiv p\operatorname{tr}(c(g)m_b)\pmod{p^2}.
\]
For $a\in\F_{p^2}$ with $a+a^p=0$ one has $\operatorname{tr}(m_a m_b)=a(b-b^p)$. This pairing on the one-dimensional $U_0$ is nonzero if $b\notin\F_p$. The $U_1$ contribution is zero, because every $m_d\tau$ has trace zero and $m_d\tau m_b=m_{db^p}\tau$. At $q<p^2/16$, the CM eigenvalues $\alpha,\bar\alpha$ of norm $q$ are distinct modulo $p$: their nonzero difference has absolute value at most $2\sqrt q<p$, whereas a nonzero element of $p\OO_K$ has absolute value at least $p$. The traces are equal over $\Z$ by Hasse's bound and the mod-$p$ congruence. Hence the trace formula forces $\theta(g)=0$. Anticyclotomy handles the other prime. Conversely, if $\theta=0$ the $U_0$ contribution is zero at every split prime, which proves the last assertion.
\end{proof}
\begin{lemma}[Common Atkin--Lehner sign at $2$]\label{lem:cm-common-w4}
Let $E_1,E_2/\Q$ have potentially good reduction at $2$, common conductor $N$ with $4\parallel N$, and isomorphic $23$-torsion Galois modules. Their associated weight-two newforms have the same $W_4$ eigenvalue.
\end{lemma}
\begin{proof}
Take $p=23$. The two local $p$-adic representations at $2$ have finite inertia images and isomorphic residual representations. Their Frobenius-semisimple Weil--Deligne representations have zero monodromy and finite inertia. For any $\tau$ in inertia the trace of $\tau$ is an integer of absolute value at most two; the trace of $\Phi\tau$, with $\Phi$ a lift of arithmetic Frobenius at $2$, is an integer of absolute value at most $2\sqrt2$. Indeed, after a common finite extension giving good reduction, the former acts as an automorphism of the geometric special fibre and the latter acts as Frobenius composed with a descent isomorphism, a degree-two endomorphism. The traces of these actions on prime-to-two Tate modules are their integral endomorphism traces. Residual congruence thus gives equality as integers in both cases. All determinants of $\Phi$ are two. Cayley--Hamilton extends the trace equalities to $\Phi^m\tau$ for all $m\in\Z$; character equality gives isomorphic Frobenius-semisimple Weil representations. Indeed, a power of $\Phi$ centralizes the finite inertia image; its eigenspace decomposition reduces semisimplicity to that for a finite group after scalar rescaling. In particular the local root numbers at two agree. By the local root number--Atkin--Lehner relation (see \cite[Remark 2.2]{KellockDokchitser}), the two newforms have the same $W_4$ eigenvalue, since $4\parallel N$.
\end{proof}

\begin{theorem}[Integral moving-family rigidity by valence and Atkin--Lehner symmetry]\label{thm:cm-integral-budget}
For every admissible prime $p$, let $E=E_b$ be as in Theorem~\ref{thm:cm-main}. Then the congruence $E[p]\simeq F[p]$ with $j(F)\in\Z$ implies $E\sim_\Q F$, without a finite-flat comparison. There is a rational isogeny of degree prime to $p$. The proof is independent of the cuspidal survival argument at every level; at $23$ it uses just the ordinary valence formula at two cusps related by Atkin--Lehner symmetry.
\end{theorem}
\begin{proof}
Apply the common quadratic normalization described above, which does not change integrality of the $j$-invariant or the residual congruence. The two conductors are then both $108p^2$. Use Lemma~\ref{lem:cm-relative}. We first show that $\theta=0$ for every admissible $p$. If $\theta\ne0$, its induced character $\Theta$ has kernel of order $p+1$. Put $h=\lfloor p/4\rfloor$ and choose a primitive cube root of unity $\omega$. Consider primitive integer pairs $(a,b)$ in the hexagon
\[
 0<\max(|a|,|b|,|a-b|)\le h,
\]
modulo simultaneous sign, and the elements $\alpha=a+b\omega$. On this hexagon the norm $a^2-ab+b^2$ is at most $h^2<p^2/16$ (use the six vertices, or the inequalities on the three coordinates). Since $0<\operatorname{N}(\alpha)<p^2$ and $p$ is inert, $(\alpha)$ is prime to $p$. Each split prime factor of $(\alpha)$ is above a good rational prime $q<p^2/16$, since $2$ is inert and $3$ ramified. The character vanishes there by Lemma~\ref{lem:cm-relative}; inert and ramified ideals away from $p$ have Frobenius fixed by conjugation, so anticyclotomy gives zero there as well. By the ray class reciprocity description, the local unit class of $\alpha$ has character equal up to sign to that of the prime-to-$p$ ideal $(\alpha)$; the latter is zero by the preceding prime-factor argument. Thus each $\alpha$ gives a class in $\ker\Theta$. Distinct primitive pairs modulo sign give distinct classes: congruence modulo rational units implies $p^2\mid ad-bc$ for the two pairs, whereas $|ad-bc|\le2h^2<p^2$. Vanishing determinant implies rational proportionality, and primitivity gives equality up to sign.

There are exactly $3\sum_{i=1}^h\varphi(i)$ such classes. Indeed the boundary of the hexagon of radius $i>1$ has six edges, each containing $\varphi(i)$ primitive pairs in its interior, and at radius one there are six primitive vertices. On the other hand the number of primitive pairs in $[1,h]^2$ is $2\sum_{i=1}^h\varphi(i)-1$, and is at least $(2-\zeta(2))h^2>0.35h^2$ by bounding the nonprimitive pairs by $\sum_{m=2}^h\lfloor h/m\rfloor^2$. Consequently $3\sum_{i=1}^h\varphi(i)>0.525h^2$. For $p\ge41$, this exceeds $p+1$, using $h\ge(p-3)/4$. At $p=23,29$ the exact counts are $30,54$, respectively. These are all the admissible primes below $41$. The contradiction gives $\theta=0$, hence split-prime trace congruence modulo $p^2$ for every admissible prime.

We next compare forms at the original level, rather than at a level enlarged by twisting. Write $N=108p^2$, $\epsilon=\chi_K$ for the quadratic character of conductor $3$, and let $F^\epsilon$ be the quadratic twist. The twist $E^\epsilon$ has equation $y^2=x^3-27b$, hence is linked to $E$ by the standard three-isogeny \cite{Silverman1,Silverman2}, whose formula is recalled in \eqref{eq:cm-three-isogeny} below (this formula is valid for every $b\ne0$ and does not use the classification theorem). In particular $E^\epsilon[p]\simeq E[p]$. Thus $F^\epsilon[p]\simeq E[p]$ and $j(F^\epsilon)=j(F)\in\Z$. The same local conductor argument, applied to $E[p]\simeq F^\epsilon[p]$, gives $N_{F^\epsilon}=N$. By modularity \cite{Modularity}, the three normalized newforms $f_E,f_F,f_{F^\epsilon}$ all belong to $S_2(\Gamma_0(N))$. At primes away from $3$ their twist coefficients satisfy the usual quadratic-twist identities (at the additive primes $2,p$ the coefficients vanish). At $3$ all three forms have additive reduction, so coefficients at indices divisible by $3$ vanish. Therefore the coefficientwise twist agrees with $f_{F^\epsilon}$ even at the ramified prime, and the CM self-twist of $f_E$ holds coefficientwise. We can consequently form
\[
 H=f_F+f_{F^\epsilon}-2f_E\in S_2(\Gamma_0(N)).
\]
Put $\mu(N)=[\mathrm{SL}_2(\Z):\Gamma_0(N)]=N\prod_{q\mid N}(1+q^{-1})$ and $B_0=\mu(N)/6=36p(p+1)$, the ordinary characteristic-zero valence bound. For $p\ge29$ take $B=B_0$. At $p=23$ take $B=B_0/2=9936$. In both cases $4\sqrt B<p^2$ and $2B^{1/4}<p$: both are equivalent to $16B<p^4$, which follows from $p^3>576(p+1)$ for $p\ge29$. For $p=23$ they follow directly from $B=9936$.

At split good primes $q\le B$, the extra trace digit and Hasse give equality of traces. At inert good primes $q\le\sqrt B$, the CM trace is zero and the residual congruence gives $a_q(F)=0$ by Hasse. If an index $m\le B$ is divisible by a bad prime, all three coefficients vanish. Otherwise, when $\epsilon(m)=-1$, the two $F$ coefficients cancel and the CM coefficient is zero. When $\epsilon(m)=1$, either at least two distinct inert primes divide $m$ to odd exponent, in which case the smaller is at most $\sqrt B$ and both coefficients vanish, or all inert exponents are even, in which case every inert divisor is at most $\sqrt B$ and the corresponding prime-power coefficients agree. Together with split-prime trace equality, multiplicativity and the Hecke recurrence give zero coefficients of $H$ through $B$.

If $p\ge29$, then $B=B_0$, so the vanishing order at $\infty$ exceeds the valence bound and $H=0$. If $p=23$, Lemma~\ref{lem:cm-common-w4} gives the same $W_4$ eigenvalue for $f_E,f_F,f_{F^\epsilon}$: the conductor and residual-congruence hypotheses have just been verified for all three curves. Thus $H$ lies in that eigenspace. The cusp $W_4\infty$ differs from $\infty$: a representative matrix is $\left(\begin{smallmatrix}4a&b\\N&4\end{smallmatrix}\right)$ with $4a-(N/4)b=1$, and its image cusp has odd denominator $N/4$ in lowest terms. The Atkin--Lehner automorphism preserves the order of a modular form in a local parameter at the corresponding cusp. Consequently the vanishing order of $H$ is at least $B+1$ at both cusps. Since $2(B+1)>B_0$, the valence formula forces $H=0$ also in this case.

Comparison at all split good primes and at squares of inert good primes now gives equality of all common good traces (use $a_{q^2}=a_q^2-q$), hence a rational isogeny by Faltings \cite{Faltings}.

Undo the common twist. If the degree of a rational isogeny is divisible by $p$, its kernel meets $E[p]$ nontrivially. Irreducibility forces it to contain all of $E[p]$, so the isogeny factors over $\Q$ through $[p]$. Repeating this operation gives a rational isogeny of degree prime to $p$. This finishes the proof.
\end{proof}
\begin{theorem}[Known CM isogeny class; cf.~\cite{ChiloyanLozano}]\label{thm:cm-isoclass}
Let $b\in\Q^\times$ and suppose some rational prime $r\ge5$ satisfies $3\nmid v_r(b)$. Then the rational isogeny class of $E_b:y^2=x^3+b$ consists of precisely two rational isomorphism classes, represented by $E_b$ and $E_{-27b}$. They are joined by a rational cyclic isogeny of degree three.
\end{theorem}
\begin{proof}
This is the two-vertex, degree-three case of \cite[Section~3, Table~5]{ChiloyanLozano}. We include a direct proof. Over $\C$ the endomorphism ring is the maximal order $\OO_K$ of $K=\Q(\sqrt{-3})$. For a cyclic isogeny of prime degree $s$, the target endomorphism ring contains $\Z+s\OO_K$, by transporting endomorphisms through the isogeny and its dual. Thus its conductor is $1$ or $s$. If $s\ge5$, the order of conductor $s$ has class number $(s-\chi_K(s))/3>1$ by the quadratic order class-number formula (the unit index is three). Its singular moduli therefore cannot be rational. A target with maximal order corresponds to an $\OO_K$-stable lattice overlattice, so its kernel must be an $\OO_K$-stable line in $E_b[s]$. At an inert prime there is no such line; at a split prime there are two, interchanged by complex conjugation. Neither is rational. This excludes all rational cyclic isogenies of prime degree $s\ge5$.

A rational cyclic subgroup of order two would require a rational root of $x^3=-b$, which the valuation at $r$ excludes. The third division polynomial is $3x(x^3+4b)$. A rational cyclic subgroup of order three corresponds to a rational $x$-coordinate of its two nonidentity points. Only $x=0$ is possible, again by the valuation at $r$. The standard degree-three quotient \cite{Silverman1,Silverman2} is $E_{-27b}$; explicitly, on the affine open where $x\ne0$, it is given by
\begin{equation}\label{eq:cm-three-isogeny}
 (x,y)\longmapsto\left(\frac{x^3+4b}{x^2},\frac{y(x^3-8b)}{x^3}\right).
\end{equation}
Its target satisfies the same valuation hypothesis. Repeating the argument there gives only its three-isogeny to $E_{729b}$, which is isomorphic to $E_b$ by scaling by three. The two displayed classes are distinct since $-27$ is not a rational sixth power.

Finally, choose a rational isogeny of smallest degree from $E_b$ to any curve in its rational isogeny class. If its kernel were not cyclic, it would contain $E_b[s]$ for some prime $s$ and factor through $[s]$, contrary to minimality. A rational cyclic kernel has rational characteristic subgroups of each order dividing its size. The resulting chain of rational prime-degree isogenies can therefore visit only the two classes just described. This proves exhaustiveness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cm-main}]
An isomorphism at depth $n$ induces the isomorphism on $p$-torsion. Corollary~\ref{cor:cm-moving-integral} supplies integrality, and Theorem~\ref{thm:cm-integral-budget} gives a rational isogeny. Since $v_p(b)\equiv\alpha(p)\not\equiv0\pmod3$, Theorem~\ref{thm:cm-isoclass} identifies the two possible rational isomorphism classes. Conversely the identity and the three-isogeny give the required isomorphisms at every depth for $E_b$ and $E_{-27b}$, respectively. This completes the proof of Theorem~\ref{thm:cm-main}.
\end{proof}

\section{Rational points on the paired twists}\label{sec:cm-pairings}
For a unit $a\in(\Z/p^n\Z)^\times$, let $Y_{E_b}^a(p^n)$ be the fine moduli curve of pairs $(F,\varphi)$, where $F$ is an elliptic curve and $\varphi:E_b[p^n]\to F[p^n]$ is a group-scheme isomorphism of multiplier $a$:
\[
 e_{F,p^n}(\varphi P,\varphi Q)=e_{E_b,p^n}(P,Q)^a.
\]
Here the reference group scheme is base changed to the test scheme. Write $X_{E_b}^a(p^n)$ for the smooth projective compactification of $Y_{E_b}^a(p^n)$, with boundary the cusps (\cite[Proposition~3.2.15, Corollary~3.2.17]{StudniaModuli}). Scalar multiplication of a marking by $u$ induces an isomorphism with the compactified twist of multiplier $u^2a$ (\cite[Remark~3.2.16]{StudniaModuli}). Since $p$ is odd, write $X^+$ and $X^-$ for the twists represented by a square and a nonsquare unit, respectively.
\begin{theorem}[Paired rational-point classification]\label{thm:cm-pairings}
In the setting of Theorem~\ref{thm:cm-main}, there are no rational cusps at any depth, and the rational-point counts are
\[
\begin{array}{c|cc}
 &\#X^+(\Q)&\#X^-(\Q)\\\hline
 p\equiv11\pmod{12}&2&0\\
 p\equiv5\pmod{12}&1&1.
\end{array}
\]
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:cm-main}, the only possible target classes are $E_b$ and $E_{-27b}$. The residual image is the full nonsplit Cartan normalizer by \cite[Section 4.1]{StudniaVtwo}. Its endomorphism centralizer over $\F_p$ is exactly $\F_p$: commuting with the Cartan gives multiplication by a member of $\F_{p^2}$ and commuting with the conjugating involution forces it into $\F_p$. By reduction, subtraction of a scalar lift and division by $p$, induction gives scalar centralizer over $\Z/p^n\Z$ as well. Thus every marking of either target differs from a fixed marking by multiplication by a unit. The identity marking has multiplier one, and the three-isogeny marking has multiplier three by Weil-pairing compatibility (cf. \cite[Section~1]{CF}). Prescribing $a$ imposes respectively $u^2=a$ or $3u^2=a$. When solvable there are exactly two unit solutions, related by $[-1]$ on the target. They give one rational moduli point; rational automorphisms of either $j=0$ curve are precisely $\{1,-1\}$. At level $p^n\ge3$ the marking is rigid \cite{KatzMazur}. Applying \cite[Proposition~3.2.15]{StudniaModuli} over $\Q$ to $G=E_b[p^n]$ with the pairing $e_{E_b,p^n}^a$ gives the fine moduli scheme $Y_{E_b}^a(p^n)$. Its rational points are thus precisely rational isomorphism classes of marked pairs, so the count exhausts the noncuspidal points. Quadratic reciprocity gives $(3/p)=1$ for $p\equiv11\pmod{12}$ and $-1$ for $p\equiv5\pmod{12}$, the only possibilities for admissible $p$.

A cusp on the level-$p$ twist has a Galois-equivariantly associated line in the marked torsion module, given by the multiplicative subgroup of the Tate degeneration. A rational cusp would therefore give a rational invariant line, contrary to the nonsplit Cartan in the residual image. For $n>1$, restriction of markings extends to a morphism $X_{E_b}^a(p^n)\to X_{E_b}^{\bar a}(p)$ over the $j$-line, where $\bar a=a\bmod p$ (\cite[Proposition~3.2.14]{StudniaModuli}). A rational cusp at higher depth would therefore map to a rational cusp at depth one. This proves the counts.
\end{proof}

\section{Integrality without a given CM reference}\label{sec:cm-integral}
\begin{theorem}[Six cubic Artin conductors]\label{thm:cm-six}
Suppose $p$ is admissible, $F/\Q$ has full nonsplit Cartan-normalizer residual image, and inertia at $p$ is properly contained in the Cartan. Suppose its associated cubic Artin representation is induced from a nontrivial ring class character of an order of discriminant $-\mathcal D$, with
\[
 \mathcal D\in\{44,76,108,172,268,652\},
\]
and $p$ is inert in the quadratic field of the order. Then $j(F)\in\Z$, except that the argument here gives no conclusion for $(\mathcal D,p)=(652,23)$. At $(\mathcal D,p)=(652,29)$ no such elliptic curve exists. No CM reference, height bound or conductor bound on $F$ is assumed.
\end{theorem}
\begin{proof}
The weighted single-factor theorem (Theorem~\ref{thm:cm-single-factor}) applies whenever $J\not\equiv0\pmod p$. This criterion is now independent of $p>\mathcal D$, separability of the reduced class polynomial, and special descendant vertices. For the first five parent invariants, the factorizations of $|J|$ are $2^{15}$, $2^{15}3^3$, $2^{15}3\cdot5^3$, $2^{18}3^35^3$, and $2^{15}3^35^3 11^3$, respectively; all their prime divisors are at most $11$. The last has
\[
 |J|=2^{18}3^3 5^3 23^3 29^3.
\]
Thus for admissible inert primes the only excluded cases are $(652,23)$ and $(652,29)$, with zero parent. Indeed the corresponding reductions of the three descendants coincide, since $\Phi_2(0,Y)=(Y-54000)^3$. The next lemma excludes $(652,29)$ by a separate residual obstruction. This completes the result except for $(652,23)$, without an exceptional cyclotomic ideal computation at any level. 
\end{proof}

\begin{lemma}[Scalar Frobenius at the collapsed level $29$]\label{lem:cm-collapsed29}
There is no residual realization in Theorem~\ref{thm:cm-six} with $(\mathcal D,p)=(652,29)$.
\end{lemma}
\begin{proof}
Put $K=\Q(\sqrt{-163})$, $w=(1+\sqrt{-163})/2$, so $w^2-w+41=0$. Take the explicit maximal-order CM model
\[
 E_0:y^2+y=x^3-2174420x+1234136692.
\]
A direct calculation gives its Weierstrass discriminant and invariant:
\[
 \Delta(E_0)=-163^3,\qquad j(E_0)=-262537412640768000.
\] In particular it has good reduction at $29$ and $227$. Its mod-$29$ restriction to $G_K$ is a multiplication character $\lambda_0$ into $\F_{29^2}^\times$. The alleged curve has a Cartan character $\lambda$ on $G_K$. Orient the two Cartan identifications so their ratio $\eta=\lambda/\lambda_0$ is killed on inertia at $29$ by its twelfth power: the two level-two fundamental-character exponents in \cite[Lemma 2.12 and its proof]{BFLvTwo} are $1\pm(p^2-1)/e$ and $p\mp(p^2-1)/e$, where $e\in\{1,2,3,4,6\}$, while good supersingular reduction has exponents $1,p$. At every other prime the twelfth powers of both inertia characters are trivial: potentially good inertia acts through elliptic-curve automorphisms of exponent dividing $12$, and potentially multiplicative residual inertia is scalar of order at most two. The class number of $K$ is one, so the everywhere-unramified character $\eta^{12}$ is trivial. Equality of the two determinants also gives $\eta^{30}=1$. Thus $\eta^6=1$, and its projective values have order dividing three (the scalar subgroup contains $\{1,-1\}$).

Now take $q=227=\operatorname{N}_{K/\Q}(-9+2w)$, a split prime, and $\gamma=-9+2w$. Its class modulo $2\OO_K$ is $1$, so the prime of $K$ generated by $\gamma$ has trivial value under the specified cubic ring class character of conductor two, as does its conjugate. The CM Frobenius eigenvalue $\lambda_0(h)$ at a lift $h$ of Frobenius at $q$ is the reduction of $\gamma$ up to sign or conjugation: its principal ideal is one of these two prime ideals and the units of $\OO_K$ are $\{\pm1\}$. Direct multiplication in $\F_{29}[w]/(w^2-w+41)$ gives $\gamma^3=7$. Hence the projective class of $\lambda(h)$ has order dividing three. The cubic Cartan quotient is nontrivial on the unique order-three projective subgroup, because $p+1=30$ is divisible by three but not nine. As the prescribed character is trivial at $q$, the residual matrix of every such Frobenius lift is scalar.

By \cite[Proposition 2.1.3]{StudniaVtwo}, potentially multiplicative reduction at $q$ would require $q\equiv\pm1\pmod{29}$, whereas $227\equiv24\pmod{29}$. Thus $F$ is potentially good at $q$. On its $29$-adic Tate module a Frobenius lift has integral trace $t$, determinant $q$, and $t^2\le4q$: after attaining good reduction, the lift acts through a degree-$q$ Frobenius followed by the descent isomorphism of the special fibre, whose trace is an integer by the degree pairing. A matrix of the form $aI+pM$ has characteristic-polynomial discriminant $p^2((\operatorname{tr}M)^2-4\det M)$. Therefore $29^2\mid t^2-4q$. Since $q$ is prime, $t^2\ne4q$, and $0<4q-t^2\le908$. The only possible positive multiple of $29^2=841$ is $841$, giving $t^2=67$, impossible. This certificate does not use any central-value nonvanishing or the cuspidal survival theorem.
\end{proof}

\begin{remark}
The two zero-parent cube cases are failures of this weighted contrast, not evidence for nonintegral curves. Lemma~\ref{lem:cm-collapsed29} excludes one of them independently; the remaining pair $(652,23)$ is open in the present argument. The principal moving-family result does not use either cube case.
\end{remark}

\appendix
\section{Exact arithmetic checks}\label{app:cm-certificates}
The following finite calculations check the arithmetic normalizations and integer data used in Sections~\ref{sec:cm-CMsurvival} and \ref{sec:cm-integral}. They are not an assumption of the uniform survival theorem or a verification of its geometric or spectral inputs. A standalone Python~3 script, \texttt{check\_cm.py}, accompanies the source and uses only exact integer and finite-field operations. It requires Python~3.8 or later and no third-party packages. The command \texttt{python3 check\_cm.py} reproduces the accompanying output.

\subsection{Integer data}
For each parent $J$, trial division by primes at most $4d$ exhausts the prime divisors of $J,J-1728,J-54000,J-287496$. The identity $1728-J=|D_K|s^2$ holds with the following positive integers:
\[
\begin{array}{c|rrrrrr}
 d&11&19&27&43&67&163\\\hline
 s&56&216&2024&4536&46872&40133016.
\end{array}
\]
The script also verifies the factorizations of $J$ in the proof of Theorem~\ref{thm:cm-six}, the discriminant and $j$-invariant of the explicit CM model in Lemma~\ref{lem:cm-collapsed29}, and the equalities $\operatorname N(-9+2w)=227$, $(-9+2w)^3=7$ in the residue algebra at $29$. It checks that $67$ is not a square.

\subsection{Direct checks of the weighted identity}
For each admissible inert $p\le1000$ in the six parent settings with $J\not\equiv0\pmod p$, construct $\F_{p^2}$ by adjoining a square root of the least positive nonsquare modulo $p$. Obtain $x$ from the degree-three equation for $t_p$, or take $x=1/2$ at a special parent. Compute the three quotient parameters by finite-field square roots. Evaluate $H_p$ and $H'_p$ directly at the distinct members of each Legendre orbit using Horner's rule. The product of these derivative values is raised to $6$ divided by the number of distinct parameters, which equals the automorphism weight. This independently evaluates $\mathcal P_p$ without using the transformation law \eqref{eq:cm-legendre-product}. Check \eqref{eq:cm-legendre-product} at all orbit parameters, the exact two-isogeny ratio \eqref{eq:cm-exact-isogeny-correction} for both choices of square root, the Frobenius action on the three descendants, and the two contrasts \eqref{eq:cm-norm-contrast} and \eqref{eq:cm-square-contrast}. Finally check $1<o_p\mid M_p$ and, when $2\mid o_p$, the individual contrast's $2$-primary order and the divisibility $2o_p\mid M_p$. The script also checks the counts of primitive pairs at $p=23,29$.

The number of tested parent-level pairs is
\[
\begin{array}{c|rrrrrr|r}
 4d&44&76&108&172&268&652&\text{total}\\\hline
 \text{passed}&27&29&55&25&23&28&187.
\end{array}
\]
The zero-parent cases $(652,23)$ and $(652,29)$ are excluded from these tests. For the moving family, some representative values (including collisions and dyadic orders) are:
\begin{center}
\begin{tabular}{rrr}
\toprule
$p$ & $t_p$ & $\ord(t_p)$\\\midrule
23&6&11\\
29&7&7\\
41&16&5\\
47&16&23\\
59&35&29\\
83&70&41\\
101&88&25\\
257&32&16\\
353&352&2\\
401&39&5\\\bottomrule
\end{tabular}
\end{center}
At $p=23$ the three descendant invariants are $19,19,3$ in $\F_{23}$; the weighted identity remains valid. The script and its output record the test domain explicitly. These checks do not replace the all-prime proof.

\subsection{Finite Brandt-matrix checks}\label{app:cm-brandt}
The separate script \texttt{check\_brandt.py} carries out exact linear algebra at the moving-family primes $23$, $29$, $41$, $257$, and $353$. This calculation tests the Hecke action and the cuspidal orders by a method distinct from the evaluation of the CM derivative ratios. It uses Python~3 and SymPy (version~1.14.0 in the recorded run); the finite-field routines are shared with \texttt{check\_cm.py}. All coefficient arithmetic is exact.

First obtain the complete supersingular set by factoring $H_p$ over $\F_p$ and taking its roots in $\F_{p^2}$, then applying the Legendre $j$-map. For $q=2,3$, the column of $T_q$ at $[j]$ is recovered by factoring $\Phi_q(j,Y)$ over this set, with the multiplicity of a root retained. The classical modular polynomial coefficients agree with the tables in \cite{SutherlandModPolys}. Each column has sum $q+1$. The program constructs $T_p$ by Frobenius, checks pairwise commutativity and weighted self-adjointness, and restricts these matrices to the integral basis $[j]-[j_*]$ of $X^0$, with one fixed $j_*$. It also reconstructs all the distinct-root products from the full set of Hasse roots. For every prime $r\mid M_p$, it verifies \eqref{eq:cm-raw-equivariance} on this integral basis for $T_2,T_3,T_p$, using the multiplicative $r$-primary projection in place of a discrete logarithm. In particular $T_2$ is checked even though it is excluded from the raw Legendre relation \eqref{eq:cm-legendre-raw-hecke}.

The characteristic polynomial of $T_2$ on $X^0\otimes\Q$ is squarefree at each of the five levels. Its irreducible rational factors therefore separate the rational newform orbits: over a splitting field $T_2$ has simple eigenvalues, and every commuting Hecke operator preserves each eigenspace. If $P_i$ is the factor for orbit $i$, the projection of $D_+$ to this orbit is nonzero precisely when $(\prod_{j\ne i}P_j)(T_2)D_+\ne0$. The program computes this test and the scalar $T_p$ on the orbit. In the notation of Theorem~\ref{thm:cm-single-factor}, this determines the rational support of $U_+$, without reducing individual projectors modulo $r$.

We can also recover actual cuspidal orders in these examples. Let $P_{i,q}$ be the characteristic polynomial of $T_q$ on the rational orbit $i$ and $c_i=\operatorname{ord}(\pi_i(c_p))$. By Cayley--Hamilton, $P_{i,q}(T_q)$ annihilates the corresponding quotient, so
\[
 c_i\mid u_i:=\gcd\bigl(M_p,P_{i,2}(3),P_{i,3}(4),1-a_p(f_i)\bigr).
\]
Here the last argument is zero for sign $+1$. By Emerton's product formula \cite[Theorem B(vii)]{EmertonOptimal}, $\prod_i c_i=M_p$. In all five computations $\prod_i u_i=M_p$, so $c_i=u_i$ for every orbit. This determines the actual orders, rather than just the congruence classes of a few Hecke eigenvalues. No assertion that $T_2,T_3$ integrally generate the full Hecke algebra is needed.

For a union of orbits the cuspidal order in its optimal quotient equals the product of the $c_i$ for the union. To see this, choose a chain of Hecke-stable abelian subvarieties from the connected kernel of the quotient to $J_0(p)$, with successive quotients corresponding up to isogeny to the individual orbits in the union. If $B_1\subset B_2$ are successive terms, the cuspidal group of the optimal subquotient $B_2/B_1$ is $(C\cap B_2)/(C\cap B_1)$, where $C=\langle c_p\rangle$. Its order depends only on the annihilator by \cite[Theorem 4.13(i)]{EmertonOptimal} and hence is $c_i$. Multiplication over the chain telescopes to the actual image order in the given quotient.

\begin{center}
\small
\begin{tabular}{rrrrrr}
\toprule
$p$ & $\dim X^0$ & $\dim U_+$ & $M_p$ & $o_p$ & $\operatorname{ord}(\pi_+(c_p))$\\
\midrule
23 & 2 & 2 & 11 & 11 & 11\\
29 & 2 & 2 & 7 & 7 & 7\\
41 & 3 & 3 & 10 & 5 & 10\\
257 & 21 & 14 & 64 & 16 & 64\\
353 & 29 & 18 & 88 & 2 & 88\\
\bottomrule
\end{tabular}
\end{center}
At $p=257$ the supported orbit has dimension $14$ and cuspidal order $64$, while the dimension-$7$ negative-sign orbit has order one. At $p=353$ the three supported orbits have dimensions $1,3,14$ and cuspidal orders $2,2,22$, respectively; the negative-sign orbit has dimension $11$ and order one. In particular the actual Eisenstein cuspidal orders at the two dyadic levels are consistent with Theorems~\ref{thm:cm-survival} and \ref{thm:cm-single-factor}. The computations use Emerton's theorem to interpret the orders and Lemma~\ref{lem:cm-toric-support} to interpret the spectral support as central-value nonvanishing; they do not independently compute the central $L$-values or prove those external inputs.

\paragraph{Code availability.} The two scripts and their recorded text outputs accompany the source. To reproduce the computations, run both scripts in the same directory with Python~3.9 or later and SymPy~1.14.0 installed for the second script. Assertions must be enabled. Neither script uses numerical approximations to central values or a finite-range hypothesis in the proof.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\begin{thebibliography}{99}
\bibitem{AuerTop} R. Auer and J. Top, \emph{Legendre elliptic curves over finite fields}, J. Number Theory \textbf{95} (2002), 303--312, Proposition 3.1. \href{https://arxiv.org/abs/math/0106273}{arXiv:math/0106273}.

\bibitem{BT} B. Bakker and J. Tsimerman, \emph{$p$-torsion monodromy representations of elliptic curves over geometric function fields}, Ann. of Math. (2) \textbf{184} (2016), 709--744. \url{https://annals.math.princeton.edu/2016/184-3/p02}.

\bibitem{BFLvTwo} M. Bisatt, L. Furio and D. Lombardo, \emph{Explicit $p$-adic Hodge theory for elliptic curves and non-split Cartan images}, preprint (2026), \href{https://arxiv.org/abs/2603.04021v2}{arXiv:2603.04021v2}.

\bibitem{Modularity} C. Breuil, B. Conrad, F. Diamond and R. Taylor, \emph{On the modularity of elliptic curves over $\Q$: wild 3-adic exercises}, J. Amer. Math. Soc. \textbf{14} (2001), 843--939.

\bibitem{Brock} B. W. Brock, \emph{Superspecial curves of genera two and three}, Ph.D. thesis, Princeton University, 1993, Theorem 1.9A (as cited in \cite[Section~3]{AuerTop}).

\bibitem{CST} L. Cai, J. Shu and Y. Tian, \emph{Explicit Gross--Zagier and Waldspurger formulae}, Algebra Number Theory \textbf{8} (2014), 2523--2572. \href{https://doi.org/10.2140/ant.2014.8.2523}{doi:10.2140/ant.2014.8.2523}.

\bibitem{ChiloyanLozano} G. Chiloyan and A. Lozano-Robledo, \emph{A classification of isogeny-torsion graphs of $\Q$-isogeny classes of elliptic curves}, Trans. London Math. Soc. \textbf{8} (2021), 1--34. \href{https://doi.org/10.1112/tlm3.12024}{doi:10.1112/tlm3.12024}.

\bibitem{CoxRing} D. A. Cox, \emph{Primes of the Form $x^2+ny^2$: Fermat, Class Field Theory, and Complex Multiplication}, Wiley, 1989, \S7 (especially Proposition 7.22 and Theorem 7.24).

\bibitem{CF} J. E. Cremona and N. Freitas, \emph{Global methods for the symplectic type of congruences between elliptic curves}, Rev. Mat. Iberoam. \textbf{38} (2022), 1--32. \href{https://doi.org/10.4171/RMI/1269}{doi:10.4171/RMI/1269}.

\bibitem{DR73} P. Deligne and M. Rapoport, \emph{Les sch\'emas de modules de courbes elliptiques}, in Modular Functions of One Variable II, Lecture Notes in Mathematics 349, Springer, 1973, 143--316.

\bibitem{EmertonOptimal} M. Emerton, \emph{Optimal quotients of modular Jacobians}, Math. Ann. \textbf{327} (2003), 429--458. \href{https://www.math.uchicago.edu/~emerton/pdffiles/optimal.pdf}{Author's preprint}, Corollary 4.11, Theorem 4.13 and Theorem B.

\bibitem{Faltings} G. Faltings, \emph{Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern}, Invent. Math. \textbf{73} (1983), 349--366.

\bibitem{GJLY} E. Gonz\'alez-Jim\'enez, A. Lozano-Robledo and B. York, \emph{Models of CM elliptic curves with a prescribed $\ell$-adic Galois image}, J. Number Theory \textbf{277} (2025), 19--62. \href{https://doi.org/10.1016/j.jnt.2025.03.001}{doi:10.1016/j.jnt.2025.03.001}.

\bibitem{GrossHeights} B. H. Gross, \emph{Heights and the special values of $L$-series}, in Number Theory (Montreal, Que., 1985), CMS Conf. Proc. \textbf{7}, Amer. Math. Soc., Providence, RI, 1987, 115--187.

\bibitem{KatzMazur} N. M. Katz and B. Mazur, \emph{Arithmetic Moduli of Elliptic Curves}, Annals of Mathematics Studies 108, Princeton University Press, 1985.

\bibitem{KellockDokchitser} L. Cowland Kellock and V. Dokchitser, \emph{Root numbers and parity phenomena}, Bull. London Math. Soc. \textbf{55} (2023), 2557--2597, Remark 2.2, \href{https://doi.org/10.1112/blms.12931}{doi:10.1112/blms.12931}.

\bibitem{KLZ} G. Kings, D. Loeffler and S. L. Zerbes, \emph{Rankin--Eisenstein classes and explicit reciprocity laws}, Camb. J. Math. \textbf{5} (2017), 1--122 (including the corrigendum appended in November 2023).

\bibitem{LecouturierHigher} E. Lecouturier, \emph{Higher Eisenstein elements, higher Eichler formulas and rank of Hecke algebras}, \href{https://arxiv.org/abs/1709.09114v2}{arXiv:1709.09114v2} (2018); published in Invent. Math. \textbf{223} (2021), 485--595, \href{https://doi.org/10.1007/s00222-020-00996-1}{doi:10.1007/s00222-020-00996-1}. Theorem and equation numbering (including Theorems 2.1, 3.11, 3.15, 3.16, 3.18 and Lemma 2.12) refers to the arXiv v2; the exact product identity needed here is proved directly in Section~\ref{sec:cm-eisenstein}.

\bibitem{MayleRouse} J. Mayle and J. Rouse, \emph{Rational points on modular curves via maps to elliptic curves with rank zero}, Res. Number Theory \textbf{12} (2026), article 112. \href{https://doi.org/10.1007/s40993-026-00817-z}{doi:10.1007/s40993-026-00817-z}.

\bibitem{MazurEisenstein} B. Mazur, \emph{Modular curves and the Eisenstein ideal}, Publ. Math. Inst. Hautes \`Etudes Sci. \textbf{47} (1977), 33--186, in particular the prime-level cuspidal subgroup and Eisenstein Hecke action.

\bibitem{Neukirch} J. Neukirch, \emph{Algebraic Number Theory}, Grundlehren der mathematischen Wissenschaften 322, Springer, 1999.

\bibitem{Silverman2} J. H. Silverman, \emph{Advanced Topics in the Arithmetic of Elliptic Curves}, Graduate Texts in Mathematics 151, Springer, 1994.

\bibitem{SutherlandModPolys} A. V. Sutherland, \emph{Tables of classical modular polynomials}, \url{https://math.mit.edu/~drew/ClassicalModPolys.html}; see R. Br\"oker, K. Lauter and A. V. Sutherland, \emph{Modular polynomials via isogeny volcanoes}, Math. Comp. \textbf{81} (2012), 1201--1231, \href{https://doi.org/10.1090/S0025-5718-2011-02508-1}{doi:10.1090/S0025-5718-2011-02508-1}.

\bibitem{Silverman1} J. H. Silverman, \emph{The Arithmetic of Elliptic Curves}, second ed., Graduate Texts in Mathematics 106, Springer, 2009.

\bibitem{StudniaModuli} E. Studnia, \emph{Compactified moduli spaces and Hecke correspondences for elliptic curves with a prescribed $N$-torsion scheme}, preprint (2026), \href{https://arxiv.org/abs/2504.06855v2}{arXiv:2504.06855v2}. Numbered citations refer to this version.

\bibitem{StudniaVtwo} E. Studnia, \emph{Congruences modulo $23$ to $y^2=x^3-23$ are trivial}, preprint, version dated 1 October 2025, \href{https://arxiv.org/abs/2507.20801v2}{arXiv:2507.20801v2}. Numbered citations refer to this version.
\end{thebibliography}
\end{document}